\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hmargin=1.15in,vmargin=1.11in]{geometry}
\usepackage{etoolbox,afterpage}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalfont\small\authors}{}{\PackageError{author}{The author block could not be set}{}}
\makeatother
\usepackage[hidelinks,bookmarksnumbered,linktocpage=true]{hyperref}
\hypersetup{pdftitle={Semicontinuity of Kazhdan--Lusztig cells for finite-rank Coxeter systems under four of Lusztig's properties},
pdfauthor={Yifeng Zhang}}
\allowdisplaybreaks[2]
\newcommand{\roomfor}[1]{\par
 \ifdim\pagetotal<\pagegoal
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\relax
    \newpage
  \fi
 \fi}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathcal H}

\newcommand{\ba}{\mathbf a}

\newcommand{\spc}{\operatorname{sp}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\title[Semicontinuity of Kazhdan--Lusztig cells]{Semicontinuity of Kazhdan--Lusztig
cells for finite-rank
Coxeter systems under four of Lusztig's properties}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}

\date{}
\begin{document}
\begin{abstract}
Kazhdan--Lusztig cells of a weighted Coxeter system depend on the parameters of its Hecke algebra. Bonnaf\'e conjectured that a finite rational hyperplane arrangement governs their variation. Assuming P1, P2, P4 and P15 for all nonnegative integral weights in finite rank, we construct such an arrangement from finite parabolic Schur elements. On each facet, all three cell partitions refine their counterparts on every boundary facet.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Kazhdan and Lusztig \cite{KL} introduced the canonical basis whose
multiplication defines left, right and two-sided cells. Lusztig
\cite{LusztigBook} related these partitions to the degrees of the
structure constants and formulated fifteen properties for unequal
parameters. Bonnaf\'e \cite{BonSemi} asked how the partitions change
when the parameters cross a rational hyperplane. A finite arrangement
for constancy in finite type follows from Geck's work
\cite[\S3]{Gcompute}, \cite[Proposition~5.7]{BonSemi}. When the full conjecture holds,
\cite[Proposition~3.11]{BonSemi} gives the smallest arrangement.
Our minimality result concerns constancy alone.

Among the earlier results are the finite-type computations
\cite{Gcompute,Giso}, the asymptotic description in type $B$
\cite{BI,BonnafeAsym}, the conjectures via domino insertion \cite{BGIL}
and the affine rank-two partitions \cite{Guilhot}. For the type $B$
walls, for integral specialization in finite and affine type and for
the separate question of character orders, see respectively
\cite[Theorem~4.9]{ZS}, \cite[Corollary~4.4]{ZFinite},
\cite[\S6]{ZAffine} and \cite[Theorem~1.1(1)--(2)]{ZOrder}.
The equal-parameter theory uses the positivity theorem of Elias and
Williamson \cite{EW}. For further families in which the properties
of Lusztig are known see \cite{XieComplete,GaoXie}.

Chen and Hu \cite{CHbound} proved boundedness in finite rank.
Tang \cite{TangSharp} gave the sharp bound for positive integral
weights. The largest $a$-value varies with the integral weight.
Under P1, P2 and P4, \cite[Corollary~4.13]{ZDegree} bounds
the number of distinct $a$-values independently of the weight.
We identify particular exponents that can occur. For the
numerical bounds in Theorems~\ref{th:torsion} and~\ref{th:spbound}
we can replace P2 by the following two conditions on the
rational leading ring at each value. Each finite list has a
common right identity, and there is a nonzero self-adjoint
idempotent. We use the
power-trace results of \cite[Lemmas~3.1 and~7.2]{ZCoc}, the specialization
and lift theorems of \cite[Theorems~4.5 and~4.11]{ZDegree} and the
finite character theory of \cite{GP,Giso}.

For cyclotomic Hecke algebras Chlouveraki \cite{ChlDegree} relates
degrees and valuations of Schur elements to Rouquier families.
For the cell partitions considered here we clear denominators in
the inverse Schur elements of maximal finite standard parabolics.
Differences of the resulting exponents provide the comparisons.
Taking pivots of a coefficient matrix restricts the possible degrees
further. The distinction between the partition and the order of
its levels occurs already in $A_1\times A_1$. At positive parameters
each cell is a singleton, while interchanging the two weights reverses
the relative order of the values on the two generators.

We state the results for a Coxeter system $(W,S)$ of finite rank.
Write $\bar S$ for the set of conjugacy classes of simple generators
and $\Lambda=\Z[\bar S]$ for the free abelian group on them.
A weight is a homomorphism $L:\Lambda\to\Gamma$ to a totally ordered
abelian group. It is nonnegative if $L(\bar s)\ge0$ for every $s$,
and integral if $\Gamma=\Z$. Write $v^g$ for a group-ring monomial.
For a nonzero coefficient $\deg$ returns the largest exponent and
$\deg0=-\infty$.

In the normalized Hecke algebra let $h_{x,y,z}$ be the coefficient
of $C_z$ in $C_xC_y$ in the canonical basis. The left preorder
contains $z\le_L y$ whenever this coefficient is nonzero and is
generated by these relations. Interchanging the inputs gives the
right version. Their union generates the two-sided preorder.
Cells are the respective equivalence classes. For the standard
trace $\tau$, which extracts the identity coefficient in the
standard basis, put
\[
 \ba_L(z)=\max_{x,y}\deg h_{x,y,z},\qquad
 \Delta_L(z)=-\deg\tau(C_z),\qquad
 \gamma_{x,y,z^{-1}}=[v^{\ba_L(z)}]h_{x,y,z}
\]
when the maximum exists. The integers $\gamma$ form the leading
multiplication table. The leading trace at $z$ is
$[v^{-\ba_L(z)}]\tau(C_z)$. Our assumptions at integral weights are
P1 ($\ba\le\Delta$), P2 ($\gamma_{x,y,d}\ne0$ and
$\ba(d)=\Delta(d)$ imply $x=y^{-1}$), P4 (the value weakly increases
down the two-sided preorder) and P15 (left and right coefficient
operators on a fixed value section commute for independently
extracted coefficients). See \cite[\S14]{LusztigBook} and
Section~\ref{sub:properties}.

Let $c_{\rm tor}(W)$ count the conjugacy classes of elements of
finite order. For $J\subseteq S$ maximal with $W_J=\langle J\rangle$
finite, let $s_{J,\chi,L}$ be the Schur elements defined by
$\tau|_{\HH_J}=\sum_\chi s_{J,\chi,L}^{-1}\chi$ over the splitting
field $k(v)$ of Section~\ref{sub:spchar}. Here $\chi$ runs over the
irreducible Hecke characters. A complete arrangement is a finite
collection of rational central hyperplanes in the real weight
space containing the coordinate hyperplanes. A facet fixes all
their signs. Incidence means containment of one facet in the
closure of another, and the same signs describe ordered weights.

\begin{theorem}[Main theorem]\label{th:main}
Assume P1, P2, P4 and P15 for every nonnegative integral weight of $W$.
\begin{enumerate}
\item At each such weight,
\[
 |\ba_L(W)|\le
 \dim_k\operatorname{span}_k\{s_{J,\chi,L}^{-1}\}
 \le c_{\rm tor}(W).
\]
The second inequality holds without any cell hypothesis.
\item A complete arrangement constructed from the finite parabolic
Schur elements makes all three partitions, the leading multiplication
table and the leading trace constant on each facet. Each function
$L\mapsto\ba_L(w)$ is given there by an integral linear form.
\item On a relatively open rational polyhedral cone with fixed
coordinate signs, constancy of the two-sided partition, linearity
of all the $\ba_L(w)$, and simultaneous constancy of the three
partitions, leading table and leading trace are equivalent.
There is a unique smallest complete arrangement for constancy.
\item If $F\subseteq\overline{F'}$, every cell on $F'$ is contained
in a cell on $F$ on the same side. Together with translations by
zero-weight generators, this proves the refinement inclusion of
Bonnaf\'e's Conjecture~A(b). Part {\rm(2)} proves A(a).
Generation in the opposite direction is a separate question.
\end{enumerate}
\end{theorem}

Section~\ref{sec:pre} sets out the inputs. Section~\ref{sec:frob}
bounds the number of values and determines the possible pivot
positions. Section~\ref{sec:refine} proves refinement at weak
specializations. Section~\ref{sec:fan} constructs the arrangements.
Section~\ref{sec:rigidity} proves the linearity criterion, obtains
the smallest arrangement and describes the fan for the ordered
levels. Section~\ref{sec:tests} reduces the tests for constancy
and coefficient commutation to fewer weights and proper faces.

In the test of Theorem~\ref{th:marked} the number of weights and
levels is finite. The algebras at these levels can be infinite
dimensional.

\section*{Declaration of AI use}
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist
with literature searches, proof drafting and revision, the development of
computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text
and the accompanying archive.
The author is responsible for the content of the submitted manuscript.

\section{Preliminary}\label{sec:pre}
\subsection{Weights, Hecke algebras and cells}\label{sub:weight}
Fix a Coxeter system $(W,S)$ with $S$ finite. Write $m_{st}$ for
the order of $st$, $\ell$ for word length and $\le$ for Bruhat order.
Call $K\subseteq S$ spherical if $W_K=\langle K\rangle$ is finite
and write $w_K$ for its longest element. Every finite subgroup is
contained in a conjugate of a finite standard parabolic
\cite[Proposition~29]{Cass}. In particular $c_{\rm tor}(W)$ is finite.
We use standard parabolic factorization, exchange and the subword
criterion of \cite{BjBr}. A dot marks a product of additive length.
Every antichain in Bruhat order is finite. Indeed, choose one reduced
word per index and apply Higman's lemma \cite{Higman} to the finite
alphabet $S$. Two comparable words in the subword order give
comparable elements.
Let $\bar S$ be the set of $W$-conjugacy classes in $S$.
They are the components obtained by joining pairs with finite
odd exponent. Put $\Lambda=\Z[\bar S]$ as a free abelian
group, with basis elements $\bar s$. A weight $L$ is a
homomorphism from $\Lambda$ into a totally ordered abelian
group. Write $L(s)=L(\bar s)$ and extend to $W$ by adding
along a reduced word. Replace the target by the image
$\Gamma_L$ without changing the cells
\cite[Proposition~2.2]{BonSemi}. An integral weight takes
values in $\Z$. Positive and nonnegative refer to the values
on $S$, and the zero set is $\{s:L(s)=0\}$.

Put $A_L=\Z[\Gamma_L]$, now the group ring with monomials
$v^g$. The Hecke algebra $\HH_L$ has standard basis $T_w$,
length-additive products $T_xT_y=T_{xy}$, and
$T_s^2=1+(v^{L(s)}-v^{-L(s)})T_s$. The bar involution sends
$v^g$ to $v^{-g}$ and $T_w$ to $T_{w^{-1}}^{-1}$.
Use the bar-fixed basis
\[
       C_w=T_w+\sum_{y<w}p_{y,w}T_y,\qquad
       p_{y,w}\in\bigoplus_{g<0}\Z v^g,\qquad
       C_x C_y=\sum_z h_{x,y,z} C_z .
\]
This is the negative-power convention of
\cite[\S\S3--6]{LusztigBook}, \cite[\S1]{BonSemi}.
The $A_L$-linear anti-involution $*$ inverts indices of
either basis. The standard trace $\tau(T_w)=\delta_{w,1}$
satisfies $\tau(T_xT_y)=\delta_{x,y^{-1}}$.
Superscripts or subscripts specify the weight when necessary.

For a Laurent coefficient $p$ define $\deg p$ as its largest exponent and
$\deg0=-\infty$. Write $[v^g]p$ for the coefficient at $g$ and $[C_j]h$ for the
$C_j$-coordinate of $h$.
The left preorder $\leq_L$ is generated by $z\leq_L y$
if $h_{x,y,z}\ne0$ for some $x$. The subscript here denotes
the side. Use $\leq_R$ for right multiplication and
$\leq_{LR}$ for the preorder generated by both. One may
use simple generators, since they generate the algebra.
Mutual reachability defines the left, right and two-sided
cells. Write $\sim_\bullet^X$ for the equivalence at weight
$X$, with $\bullet=L,R,LR$. A lower set contains all
predecessors of its members. Its span is an ideal on the
chosen side. For a cell $E$ the module $V_E^X$ is the
quotient of its weak lower span by its strict lower span.
It has basis indexed by $E$. A two-sided section carries
two actions and an internal multiplication. Augmentation
$v^g\mapsto1$ gives the group ring $\Z W$ and the integral
module $\widehat V_E^X$. See \cite[\S8]{LusztigBook} and
\cite[\S2]{BonSemi}.

The anti-involution $*$ interchanges left and right.
Changing signs on any set of
weight classes gives an isomorphism $T'_s\mapsto\epsilon_s T_s$,
where $\epsilon_s=-1$ on the changed classes and $1$ elsewhere.
It takes $C'_w$ to $\epsilon_w C_w$ for the resulting sign
character and commutes with $*$. Thus the preorders are
unchanged, and one twists each external action accordingly
\cite[Proposition~2.4 and Corollary~2.5]{BonSemi}.

\subsection{Arrangements and specialization}\label{sub:arr}
A finite rational arrangement is given by nonzero forms
$\lambda\in\Lambda$, up to proportionality, and is
\emph{complete} if it includes the coordinate forms.
A facet prescribes all their signs. A chamber has no zero
signs. A facet $F$ is incident to a facet $F'$ on its
boundary side, written $F\subseteq\overline{F'}$, if the
signs on $F$ are obtained from those on $F'$ by allowing
some signs to become zero. For a complete arrangement let $W_F$ be generated by
the zero-weight simple reflections on $F$. Write $\operatorname{tr}^{F}_\bullet$
for the translation equivalence of $W_F$ on the left, right
or both sides. The join $\vee$ of equivalences is the
equivalence generated by their union.

We use the ordered-weight form of Bonnaf\'e's conjectures
\cite[\S\S3.B--3.E, 4]{BonSemi}. Conjecture~A asks for a
finite complete arrangement satisfying the following for
each side.
\begin{enumerate}
\item[(a)] The partition is fixed on every facet $F$, defining
$\sim_\bullet^F$.
\item[(b)] With $C$ ranging over the incident chambers one has
\begin{equation}\label{eq:join}
          {\sim_\bullet^F}
          =\operatorname{tr}^{F}_\bullet\ \vee\
                 \bigvee_{F\subseteq\overline C}{\sim_\bullet^C}.
\end{equation}
\end{enumerate}
For this formulation by a join see
\cite[Remarks~3.5--3.6]{BonSemi}.
The inclusion from right to left in~\eqref{eq:join} is
called refinement here. The converse is generation.
When A holds, the smallest such arrangement is the essential
arrangement \cite[Proposition~3.11]{BonSemi}. Conjecture~B
uses this arrangement. Fix a cell $E$ on $F$ and a weight
in one incident chamber. The chamber cells in $E$ are to be
grouped in finitely many blocks with smaller cells placed in
the same or earlier blocks. The integral module of $E$ should
have a filtration whose sections are the direct sums of the
chamber modules in these blocks. A positive-domain statement
uses only strictly positive weights, so the translations in
\eqref{eq:join} are trivial.

See also \cite[Remark~4.4]{Guilhot}. We will ask separately whether
there is a smallest complete arrangement for A(a) alone.

\subsection{Degree and specialization inputs}\label{sub:properties}
The uniform fold bound of Chen and Hu
\cite[Theorems~1.3--1.5, (1.2)--(1.3)]{CHbound} is independent of
the parameters. In a standard product a fold is the choice, at a
simple descent $s$, of the summand with coefficient
$v^{L(s)}-v^{-L(s)}$, leaving the current index unchanged. Omit zero
summands. The negative triangular change of basis preserves a global
degree bound. For integral weights put
\[
 \ba_L(z)=\max_{x,y}\deg h_{x,y,z},\qquad
 \Delta_L(z)=-\deg\tau(C_z),\qquad
 \gamma_{x,y,z^{-1}}=[v^{\ba_L(z)}]h_{x,y,z}.
\]
Thus $\Delta$ may be infinite, and $\ba\ge0$ by $h_{1,z,z}=1$.
At ordered weights we use the same definition of $\ba$
when the maximum exists. An index $d$ is distinguished if
$\ba(d)=\Delta(d)$, and then
$n_d=[v^{-\ba(d)}]\tau(C_d)$.

By the \emph{integral hypothesis} on a zero set we mean that
every nonnegative integral weight with that zero set has the
following properties. We list the exact inputs so that the
statements for general systems are conditional only where
indicated.
\begin{enumerate}
\item[(H1)] One has $\ba\le\Delta$. The value weakly increases
on moving down the two-sided preorder. A comparison at equal
value on any side implies equivalence on that side.
\item[(H2)] The leading product
$t_xt_y=\sum_z\gamma_{x,y,z^{-1}}t_z$ on
$J=\bigoplus_w\Z t_w$ is associative, with $t_w^*=t_{w^{-1}}$.
A nonzero summand requires $x,y,z$ in one two-sided cell,
$z\sim_L y$, $z\sim_R x$ and $x\sim_L y^{-1}$.
\item[(H3)] Each left cell $D$ contains a unique distinguished
element $d$, with $d=d^{-1}$ and $n_d=\pm1$. The idempotent
$f_D=n_dt_d$ selects $D$ by right multiplication and $D^{-1}$
by left multiplication. The trace $\tau_J$ given by $n_d$ on
$t_d$ for distinguished $d$ and zero on other basis elements
satisfies $\tau_J(t_x^*t_y)=\delta_{xy}$.
\item[(H4)] On a level of $\ba$, every coefficient operator
of the left action commutes with every coefficient operator
of the right action. Here the actions are on the quotient
of the span of indices of value at least that level by the
span of those of strictly larger value.
\end{enumerate}
These are the usual consequences of Lusztig's P1--P15
\cite[\S\S14,18]{LusztigBook}. In particular (H3) uses
P2, P3, P5--P7 and P13, with no global unit required.
Under P4, condition (H4) is equivalent to the independent-parameter
identity P15 of \cite[\S14.2]{LusztigBook}. For endpoints of equal
value every contributing intermediate index must have that same
value, by P4. Extracting the two coefficients separately gives
(H4), and summing recovers P15. See also
\cite[p.~5, P15]{BonnafeAsym} and \cite[\S2, P15]{Giso}.
This argument uses neither P9 nor P10. Compare the formulation in
\cite[\S14.15]{LusztigBook},
\cite[Proposition~2.3]{ZFinite} and \cite[\S2]{ZAffine}.
For the weaker hypotheses used below, P1 and P4 refer
just to the first two statements of (H1), and P7 to
cyclic symmetry of $\gamma$. Property P2 says that
$\gamma_{x,y,d}\ne0$ for distinguished $d$ requires
$x=y^{-1}$. We use these labels also at
zero or signed weights with the same formulas.
In the numbering of \cite[\S14.2]{LusztigBook}, P9
and P11 require that a comparison at equal value
give equivalence on the left and on both sides,
respectively. P13 requires a unique distinguished
$d$ in each left cell and $\gamma_{x^{-1},x,d}\ne0$
for every $x$ of that cell.

For the sharp bound at positive integral weights see \cite[Theorem~1.1]{TangSharp}.
We use the following version for nonnegative ordered weights.
\begin{proposition}[{\cite[Proposition~5.1]{ZDegree}}]\label{prop:top}
For a nonnegative ordered weight $L$ the maximum, over all pairs
of standard basis elements, of the degrees of their products is
\begin{equation}\label{eq:topinput}
 M(L)=\max_{K\text{ spherical}}L(w_K).
\end{equation}
The same maximum holds for canonical products, and the two
multiplication tables agree at degree $M(L)$.
For nonnegative integral $L$ the values of $\ba$ are nonnegative
integers bounded by $M(L)$. For signed integral $L$ use $M(|L|)$
by Section~\ref{sub:weight}.
\end{proposition}
\begin{lemma}[Finite sign tests, {\cite[Lemma~2.1]{ZDegree}}]\label{lem:sign}
Any finite list of signs of integral linear forms at an
ordered weight is realized by an integral weight. For each
fixed length bound the columns of both transition matrices
between standard and canonical bases,
products with bounded input lengths and comparisons of
exponents can be specified by finitely many such tests, using
linear forms as the exponents.
\end{lemma}
For the specialization of a finite list of signs see also
\cite[Lemmas~4.1--4.2]{TangDom}, \cite[Lemma~2.2]{ZS} and \cite[Lemma~2.2]{ZFinite}.
In using the lemma one fixes the finite list first. Its integral
realization can depend on that list.

A weak specialization $Y\to X$ is a homomorphism
$\psi:\Gamma_Y\to\Gamma_X$ preserving nonnegativity with
$\psi Y=X$. Extension along $v^g\mapsto v^{\psi g}$,
denoted by $\spc$, identifies the standard bases. One has
\begin{equation}\label{eq:trans}
       \spc(C_w^Y)=C_w^X+\sum_{z<w}n_{zw}C_z^X,\qquad
                              n_{zw}\in\Z .
\end{equation}
Indeed both triangular changes have nonpositive exponents,
and bar invariance of the resulting entries forces exponent
zero. For positive integral walls in type $B$ this argument
occurs in \cite[proof of Lemma~4.10]{TangP}. See
\cite[Lemma~5.1]{ZS}, \cite[Lemma~2.1]{ZFinite}
and \cite[(2.1)]{ZAffine} for this comparison.
The lexicographic lift $(X,Y)$ has
$X$ as first coordinate and specializes weakly to $X$.
We will also use the description of orders in
\cite[Appendix~A, Proposition~A.6]{BonSemi}. On a
finite-rank lattice any weight is equivalent, after
identifying the image as an ordered group, to a finite
lexicographic list of real linear forms. Each successive
form is needed only on the common kernel of the preceding
ones and may be extended to the whole space. The length
of the list is at most the rank of the lattice.

We will also use real weight space and its dual lattice
$\Lambda$. A polyhedral fan is a finite collection of
closed polyhedral cones, closed under faces, with the
intersection of two cones a face of each. A complete
fan covers the space. One fan refines another if each
of its cones lies in a cone of the other. For a polytope
$K$ in the dual space, its support function sends $L$
to $\max_{x\in K}L(x)$. The normal cone of a face
consists of weights at which that entire face attains
the maximum. The normal fan has the maximal linearity
domains of the support function as maximal cones
\cite[Lemma~1.5 and the discussion following it]{FIPoly}.
The relative interior of a normal cone specifies the
exact maximizing face. A rational polytope has rational
vertices. These facts will be used in
Section~\ref{sub:normalfan}.

Let {\rm(T)} denote existence of the degree maxima together with
P1, P4 and cyclic symmetry P7. Under {\rm(T)} use the following
trace and pairing on the leading ring.
\begin{equation}\label{eq:weakorth}
 \tau_J(t_x^*t_y)=\delta_{xy},\qquad
 \tau_J(t_z)=[v^{-\ba(z)}]\tau(C_z).
\end{equation}
These identities and the leading-ring support statements hold
already under {\rm(T)} by \cite[\S4.1]{ZDegree}. More precisely,
the product is associative on each level, and a nonzero coefficient
$[t_z](t_xt_y)$ requires all three values equal and the relations
$z\sim_L y$, $z\sim_R x$ and $x\sim_L y^{-1}$ of {\rm(H2)}.
The reverse arrows come from cyclic symmetry and the trace pairing.
We use the term \emph{leading trace} for $\tau_J$.
For later use put $J[e]=\bigoplus_{\ba(w)=e}\mathbb Zt_w$.

We recall the detection, graph and specialization results of
\cite[\S\S3--4]{ZDegree}, keeping their hypotheses separate.
\begin{lemma}[{\cite[Lemma~4.2]{ZDegree}}]\label{lem:weaksigns}
At a weight satisfying (T), put
\[
 D_L(w,z)=[v^0]\big(h_{w^{-1},w,z}^L\tau(C_z^L)\big).
\]
These integers sum to one over $z$. For any nonzero term,
$\ba_L(w)=\deg h_{w^{-1},w,z}^L=-\deg\tau(C_z^L)$.
If all finite sign tests at $L$ can be realized at weights satisfying (T), then $L$ satisfies (T).
\end{lemma}
The positive-weight antecedent for the following detector is
\cite[round~4, ordered transfer, \S\S3--6]{TangNotes}. The fixed
zero-set form used here is as follows.
\begin{theorem}[{\cite[Theorem~3.1]{ZDegree}}]\label{th:local}
If (H1)--(H4) hold on the integral weights of a fixed zero set, they hold on every
ordered weight of that zero set. Each detector above has exactly one nonzero term,
equal to one, and its index $d_L(w)$ is the distinguished element of the left cell of
$w$.
\end{theorem}
An integral direction is the ray of a nonzero integral weight. Density
on a coordinate face refers to the relative simplex cut out by the
sum of its nonzero simple class weights being one. At the zero
weight the claims follow directly from group multiplication.
\begin{theorem}[{\cite[Theorem~4.7]{ZDegree}}]\label{th:dense}
P1 and P4 on a dense set of strictly positive integral directions are equivalent to
(T) on every ordered weight together with exact specialization of the $a$-filtration.
The result also holds relative to a coordinate face, including its boundary. At every
such weight the $a$-function restricts to the intrinsic $a$-function of every
standard parabolic.
\end{theorem}
At integral weights P1 and P4 imply (T), by the trace argument of
\cite[Lemma~4.1]{ZDegree}, extending the cyclic argument of
\cite[Lemmas~3.6--3.7]{XieComplete}.
\begin{proposition}[Leading graphs, {\cite[Proposition~4.9]{ZDegree}}]\label{prop:multgraph}
Under (T) and P15, the connected components of the left and right leading
multiplication graphs are exactly the corresponding cells. The graph on the left has
an edge between $y$ and $z$ if $[t_z](t_xt_y)\ne0$ for some $x$. The graph on the
right is analogous. A comparison at equal value on any side is equivalence. No global
unit is required.
\end{proposition}
We call the components of the left graph columns and those
of the right graph rows.
\begin{corollary}[{\cite[Corollary~4.10]{ZDegree}}]\label{cor:fourinputs}
Under (T), the conjunction of P2 and P15 is equivalent to (H1)--(H4). Under (T) and
P2 alone the leading rings already have integral local units, with a distinguished
signed idempotent for each column of the leading multiplication graph.
\end{corollary}
Thus under the assumptions of Theorem~\ref{th:main},
{\rm(H1)--(H4)} hold at integral and ordered weights, first on each
zero set and then by sign change. A system of local units supplies,
for any finite list of elements, a single idempotent acting as the
identity on both sides.

Let $M=\bigoplus_{w\in W}\mathbb Z c_w$ denote the coordinate lattice in the
canonical basis and $M[E]$ the coordinate span of $E\subset W$, with projection
$p_E$.
Write $M_L^{\ge b}=M[\ba_L\ge b]$ and similarly for $>,=$.
For a weak specialization $Y\to X$ with map $\psi$, set $b_w=\spc(C_w^Y)$ in
$X$-canonical coordinates. The span of the $b_w$ indexed by any subset projects by a
triangular isomorphism to its coordinate span.
\paragraph{Exact specialization.}
\begin{theorem}[{\cite[Theorem~4.5]{ZDegree}}]\label{th:height}
If $Y'$ is obtained by reversing the order on the kernel of $\psi$ and retaining the
quotient order, and (T) holds at both $Y,Y'$, then it holds at $X$ and
\begin{equation}\label{eq:height}
 \ba_X(w)=\psi(\ba_Y(w)),\qquad
 M_X^{\ge b}=\bigoplus_{\psi(\ba_Y(w))\ge b}\mathbb Z b_w .
\end{equation}
The second identity also holds for strict cuts.
\end{theorem}
To state the form before specialization, let $\Lambda'$ be a free abelian group of
finite rank, with two orders giving weights $Y,Z$ on this lattice, whose maps to the
same ordered group $\Gamma$ are both a fixed weakly increasing map $\chi$. Put
$B=\mathbb Z[\ker\chi]$. A coefficient of \emph{primary degree} $a$ is the sum of all
monomials evaluating to $a$ under $\chi$, and is denoted by $P_a$. After division by
a monomial of degree $a$ it belongs to $B$.
The underlying map from the simple classes to $\Lambda'$ is fixed.
We compare the two canonical bases in the same algebra over
$\Z[\Lambda']$. In particular $P_a$ leaves the exponents unshifted.
\begin{theorem}[{\cite[Theorem~4.4]{ZDegree}}]\label{th:relative}
Under (T) at $Y,Z$,
\begin{equation}\label{eq:relative}
 \bigoplus_{\chi(\ba_Y(w))\ge b}B C_w^Y
 =\bigoplus_{\chi(\ba_Z(w))\ge b}B C_w^Z
\end{equation}
for every $b$. In particular $\chi(\ba_Y(w))=\chi(\ba_Z(w))$.
\end{theorem}

\subsection{Operator degree and cocenter inputs}\label{sub:oppre}
In one-variable degree calculations at integral weights we may extend
scalars from $\Z[\Gamma_L]$ to $\Z[v,v^{-1}]$ and, when needed, to
$\Q[v,v^{-1}]$. This allows all integral powers of $v$, even for a
nonprimitive weight, without changing the degrees of existing entries.
Throughout this subsection fix a nonnegative integral weight $L$.
For signed integral weights the same upper bound uses $M(|L|)$,
by the sign change of Section~\ref{sub:weight}.
The operator degree of a Laurent polynomial element $x$ of finite support with rational coefficients is
$\mu(x)=\max_{y\in W}\deg(xT_y)$, where $\deg x$ is the largest standard coefficient
degree. For $x=0$ both degrees are $-\infty$.
Proposition~\ref{prop:top} bounds the maximum, and the inequality $\deg
x\le\mu(x)\le\deg x+M(L)$ holds. When {\rm(T)} holds, let $M_b(x)$ denote the left
action on the canonical
section of value $b$ and let $L_u$ denote left multiplication by
$u$ in $J[b]$. For $f=\sum_z f_z t_z$ write $\widehat f=\sum_z f_z C_z$.
Under the same hypothesis, \eqref{eq:weakorth} makes the regular
representation of $J[b]$ faithful and gives
$\langle u,v\rangle=\tau_J(v^*u)$.
At integral weights with (T), the operator bounds for canonical sections are
\begin{equation}\label{eq:tororder}
 \deg M_b(C_z)\le b,\qquad
 [v^b]M_b(C_z)=
 \begin{cases}L_{t_z}&\ba(z)=b,\\0&\ba(z)\ne b.\end{cases}
\end{equation}
These are the operator estimates of \cite[\S4.6]{ZDegree}.
A ring is right $s$-unital if every finite list admits a common right identity
\cite[Proposition~2.11]{Nystedt}. Inversion gives the left version for the leading
rings.
\begin{theorem}[{\cite[Theorem~4.11]{ZDegree}}]\label{th:opminimum}
Assume P1 and P4 at an integral weight and each $J[b]\otimes\mathbb Q$ is right
$s$-unital. For an integer $e\ge0$ and a Laurent-polynomial $x$ of degree at most
zero whose degree-zero terms have values at most $e$, there is a correction
\[
 x'=x+\sum_{\ba(z)>e}q_z C_z,\quad \deg q_z<0,
 \qquad\mu(x')\le e .
\]
The correction has finite support and may preserve self-adjointness. The same
assertion holds over the integers when the leading rings have integral local units,
in particular under P2.
\end{theorem}

The cocenter is the quotient of an algebra by the additive span of
its commutators. For spanning by minimum-length elements see
\cite[Notation~6.2 and Lemma~6.3]{NPRS}. The following stronger
form is used in the normalization $T_s^2=1+(v^{L(s)}-v^{-L(s)})T_s$.
\begin{lemma}[{\cite[Lemma~3.1]{ZCoc}}]\label{lem:torpowers}
One minimal representative $u$ of each conjugacy class suffices to span the cocenter.
If $u$ has infinite order then $\tau(T_u^j)=0$ for all $j\ge1$. Both assertions hold
under coefficient extension and reduction.
\end{lemma}
Each finite-order class admits a minimum-length representative in
a finite standard parabolic \cite[\S2.4]{ZCoc}. Enlarge that
parabolic to a maximal spherical one whenever convenient.
In characteristic $p$ the ordinary cocenter also carries the additive
map $[x]\mapsto[x^p]$, semilinear for Frobenius
\cite[Lemma~7.2]{ZCoc}.
\subsection{Finite parabolic character matrices}\label{sub:spchar}

Let $\mathcal F$ be the set of maximal spherical subsets
of $S$, including $\varnothing$ if $S$ is empty. Fix
a positive integer $m$ divisible by every finite $m_{sr}$
and take $k=\Q(\zeta_m)$, with $\zeta_m$ a primitive
$m$th root of unity. This field contains all
$\cos(2\pi/m_{sr})$ for finite $m_{sr}$, so splits every
finite standard parabolic by \cite[Theorem~6.3.8]{GP}.
Use the Laurent ring $R=k[\Lambda]$, writing its
monomials as $z^\lambda$. In $W_J$ use the parameters
$z^{[s]}$ for the ambient conjugacy classes $[s]\in\bar S$.

We use the finite parabolic matrix construction of \cite[\S2.6]{ZCoc}
from \cite[Theorem~2.12 and Corollary~5.5]{Giso}.
The map to $R[W_J]$ specializes to the identity at $z=1$.
Its determinant remains nonzero after $z^\lambda\mapsto
v^{L(\lambda)}$ since one can test it at $v=1$. Thus the ordinary
matrix representations over $k$ give matrices over $R$ which split
the finite algebra over $k(v)$ after every integral specialization,
including zero or repeated weights. Write $\chi$ for their characters
and $d_\chi$ for their dimensions.

For each such character use the Schur element
\begin{equation}\label{eq:spcharacter}
 s_{J,\chi}=\frac1{d_\chi}\sum_{u\in W_J}
    \chi(T_u)\chi(T_{u^{-1}}),\qquad
 \tau_J^{\rm std}=\sum_\chi s_{J,\chi}^{-1}\chi .
\end{equation}
Here $\tau_J^{\rm std}$ is the coefficient of $T_1$ in
the finite Hecke algebra. These are the orthogonality
relations in \cite[\S3]{Giso} for the dual bases
$T_u,T_{u^{-1}}$. In particular $s_{J,\chi}\in R$ and
$s_{J,\chi}(1)=|W_J|/d_\chi$.
All matrices and Laurent polynomials in this construction
are defined over the ring of integers of $k$ with finitely
many rational primes inverted.

\subsection{Cell formulas for examples}\label{sub:markers}
For positive integral weights in dihedral Coxeter groups the cells and values are
described in \cite[\S\S7, 8.7--8.8, 13.10--13.11]{LusztigBook}.
For the finite unequal case see also the proof of
\cite[Proposition~5.1]{Giso}. In the infinite dihedral group a nonempty reduced word has
value the maximum weight of a letter occurring in it. The identity has value zero. In
$I_2(2k)$ the possible values are zero, the simple weights, the longest-word weight,
and $kL(s)-(k-1)L(t)$ if $L(s)>L(t)$ (interchange $s,t$ for the opposite inequality),
omitting unattained values and duplicates. The additional distinguished word in the
latter case is the alternating word of length $2k-1$ beginning and ending with $s$.
For complete and right-angled diagrams and irreducible infinite nonaffine
rank-three systems use \cite[Proposition~2.2]{ZDegree}, with
\cite[Theorems~9.5--9.6 and Appendix~B]{XieComplete} in the
right-angled case and \cite[Theorems~9.1--9.2]{GaoXie} in rank three.
In a right-angled system the value is the maximum weight of a commuting
factor. These formulas extend to strictly positive ordered weights by
finite sign tests. For nonzero signed coordinates apply the formulas
for the values to the absolute weights.
\subsection{Zero weights}\label{sub:zero}
Finally, at a zero coordinate, multiplication by an element of $W_I$, with
$I=\{s:L(s)=0\}$, on either side preserves the corresponding cell. This follows from
the crossed-product description of \cite[Proposition~2.10 and
Corollary~2.13]{BonSemi}, which writes the canonical basis as products of basis
elements of a positive reflection subgroup and standard elements of $W_I$.

\begin{example}[A detector on the coordinate wall]\label{ex:detect}
In $I_2(\infty)$ put $a=L(s)=0$ and $b=L(t)>0$. Here $C_s=T_s$,
$C_s^2=1$ and $C_{st}=C_sC_t$ by triangularity. Consequently
\[
 C_{ts}C_{st}=C_t^2=(v^b+v^{-b})C_t,\qquad
 [v^0]\big((v^b+v^{-b})\tau(C_t)\big)=1 ,
\]
where the extraction is taken on the whole product. Thus the left
label of $st$ is $t$ and its value is $b$. The same label occurs
for $0<a\le b$ in \cite[Example~3.3]{ZDegree}, although the product
there has a second term. If also $b=0$, the product is $1$ and the
label becomes the identity.
\end{example}

\section{A uniform bound from finite order conjugacy classes}\label{sec:frob}

A bound on the largest degree for one weight does
not control the number of distinct degrees as the
weight varies. We now bound this number by an
invariant of the group. Write $c_{\rm tor}(W)$ for the number of finite-order
conjugacy classes, counting the identity.

At a weight satisfying {\rm(T)} put
$J_e^\Q=\Q\otimes J[e]$. Use the left multiplication
graph of Proposition~\ref{prop:multgraph}, even when
its components have not been identified with the cells.
For a component $D$ let
\[
 B_D=\bigoplus_{x\in D\cap D^{-1}}\Q t_x,\qquad
 S_D=\{x\in D\cap D^{-1}:\tau_J(t_x)\ne0\}.
\]
These depend on the weight. In particular $B_D$
is an algebra with involution, possibly without
identity. It will be called the corner of $D$.
Left multiplications preserve the columns $D$ and
right multiplications preserve the rows $D^{-1}$.
A product $t_x t_y\ne0$ requires $x$ and $y^{-1}$
in the same column by cyclic symmetry. The term
\emph{support} of the trace below refers only to
$S_D$ in this corner. Recall the inner product
$\langle u,v\rangle=\tau_J(v^*u)$ of~\eqref{eq:weakorth}.

\begin{lemma}[Finite trace support]\label{lem:finitetrace}
If $S_D$ is finite, then
\[
       f_D=\sum_{z\in S_D}\tau_J(t_z)t_z
\]
is a self-adjoint idempotent and right multiplication
by $f_D$ is projection onto $D$. If all the $S_D$
on a level are finite then the level has local units,
even integrally.
\end{lemma}
\begin{proof}
For $x,y\in D$ the product $t_y^*t_x$ is supported
on $D\cap D^{-1}$. Consequently
\[
 [t_y](t_x f_D)=\tau_J(t_y^*t_x f_D)
             =\tau_J(t_y^*t_x)=\delta_{xy}.
\]
The second equality uses orthonormality and
$\tau_J(t_z)=\tau_J(t_{z^{-1}})$. The output lies
in $D$ and an input outside $D$ gives zero. This
also proves idempotence. Use involution and sum over
the finitely many columns and inverse columns
needed for a given finite list.
\end{proof}

The first case below is \cite[Corollary~4.13]{ZDegree}. We include
it to isolate the role of P2. In the more general case we use the
power calculation again to detect pivot degrees in
Section~\ref{sub:sptrace}.
\begin{theorem}[Number of values]\label{th:torsion}
Let $L$ be a nonnegative integral weight. If P1, P2
and P4 hold at $L$, then
\begin{equation}\label{eq:torsion}
                        |\ba_L(W)|\le c_{\rm tor}(W).
\end{equation}
It suffices to assume P1 and P4 and that at each
value the rational leading ring is right $s$-unital
and contains a nonzero self-adjoint idempotent.
In particular finite support of the leading trace
in each corner, as in Lemma~\ref{lem:finitetrace},
suffices in place of P2. No bound on the number
of cells or their sizes is required.
\end{theorem}

The proof uses two properties of the standard trace.
In positive characteristic its values on $p$th powers
come from the finite order classes. In characteristic
zero a finite change to one element of each level
makes the highest term of the trace of \emph{every}
positive power independent of that power. For this
second assertion we must control the action on every
higher level, even when no finite sum of selectors
works on the entire level.

\subsection{The trace of a power}\label{sub:torpower}

Fix a prime $p$. For our integral weight reduce coefficients
modulo $p$ and work over $K=\mathbb F_p(v)$.
By \cite[Lemma~7.2]{ZCoc},
$x\mapsto[x^p]$ induces an additive Frobenius-semilinear map
on the ordinary cocenter over $K$.
See also \cite[Lemma~3.1]{VZ} in degree zero.
Composing with the standard trace gives $F_p(x)=\tau(x^p)$.
By Lemma~\ref{lem:torpowers}, the terms from infinite-order
classes vanish. Hence
\begin{equation}\label{eq:fpimage}
 F_p(\HH_L\otimes K)
     =\sum_{u} K^p\,\tau(T_u^p),\qquad
 K^p=\mathbb F_p(v^p),
\end{equation}
where $u$ runs through a single minimal representative
of each finite order class. Here and below scalar
extension in this formula uses reduction and
$v^j\mapsto v^j$ for the integral exponents.
In particular this image has dimension at most
$c_{\rm tor}(W)$ over $K^p$. We only use spanning
in the cocenter.

\subsection{Elements with controlled powers}\label{sub:powerelts}

Assume the weaker hypotheses of Theorem~\ref{th:torsion}.

For bounded lifts at positive integral parameters and the scaled
norm estimate for their products see \cite[round~18,
\texttt{main\_progress.md}, 14 November, 15:10 UTC, \S\S1--5 and 18:30 UTC,
\S37.3]{TangNotes}. In the common range of hypotheses the power
estimate for an idempotent also follows by iterating the product
estimate, using boundedness of the multiplier. We give a coefficient
argument under the algebraic assumptions above, keeping the support
and the leading term for all positive powers.
\begin{lemma}\label{lem:torlift}
For any value $e$ and any nonzero self-adjoint
idempotent $f\in J_e^\Q$, there exists a self-adjoint
Laurent polynomial element $x$ of finite support such
that for every $r\ge1$
\begin{equation}\label{eq:torallpowers}
 \begin{gathered}
 x^r=v^{-e}\widehat f+
             \sum_{\ba(z)\ge e} b_{r,z}C_z,
              \qquad \deg b_{r,z}<-e,\\
 \tau(x^r)=v^{-2e}\langle f,f\rangle+
                          \text{terms of degree less than }-2e.
 \end{gathered}
\end{equation}
For $r=1$ all corrections are on levels strictly
larger than $e$. If $f$ is integral and the leading
rings have integral local units, $x$ can be taken
integral.
\end{lemma}
\begin{proof}
Apply Theorem~\ref{th:opminimum} to $\widehat f$
and take $x$ equal to $v^{-e}$ times the corrected
element. It is supported on levels at least $e$,
and $\mu(x)\le0$. For $r\ge1$ the operator bound gives
\[
 \mu(x^r)\le r\mu(x)\le0,\qquad
 \deg x^r\le\deg x+(r-1)\mu(x)\le-e .
\]
In particular $\deg M_b(x^r)\le0$ for every $b$.
The same support condition holds for $x^r$ by P4.
On level $e$, the product with structure constants
multiplied by $v^{-e}$ has degree at most zero with
constant term the leading product. Thus the term at
$-e$ on that level is $\widehat{f^r}=\widehat f$.
If the coefficients at degree $-e$ on a level $b>e$
gave a nonzero vector $u$, then
$[v^{b-e}]M_b(x^r)=L_u$ by~\eqref{eq:tororder}.
Faithfulness contradicts the preceding operator bound.
This proves
the first formula. For the second use P1 and
$\tau_J(f)=\tau_J(f^*f)=\langle f,f\rangle$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:torsion}]
The assertion assuming P2 is \cite[Corollary~4.13]{ZDegree}.
For the weaker version choose $f_e$ and $x_e$ as in
Lemma~\ref{lem:torlift} for each $e$. Avoid primes in the
denominators of the finitely many $x_e$ and in the numerators and
denominators
of the nonzero square norms. Take a remaining prime
$p>2\max\ba_L(W)$. In characteristic $p$ we obtain
\[
                         \deg F_p(x_e)=-2e .
\]
The exponents are distinct modulo $p$. A nonzero
scalar in $K^p$ has degree divisible by $p$, so in
any nontrivial linear combination over $K^p$ the
largest degree occurs just once. These traces are
therefore independent over $K^p$. The bound follows
from~\eqref{eq:fpimage}.
\end{proof}

\begin{example}\label{ex:torpower}
Let $W=I_2(\infty)$ have simple letters $s,t$.
Each element of finite order other than $1$ is
conjugate to $s$ or $t$, and the two classes are
distinct by abelianization. Thus the bound is
three, attained at $0<L(s)<L(t)$ by the values
$0,L(s),L(t)$. In the full Hecke algebra the element
$v^{-L(s)} C_s$ already has
\[
       \tau\big((v^{-L(s)}C_s)^r\big)
              =v^{-2L(s)}(1+v^{-2L(s)})^{r-1}.
\]
One sees the three distinct residues in the power
traces of $1$ and the two normalized simple elements.
\end{example}

\subsection{The finite parabolic span}\label{sub:sptrace}

Use the finite character matrices of
Section~\ref{sub:spchar}. Put $R=k[\Lambda]$ as there.
Let $D$ be a common multiple in $R$ of all the
$s_{J,\chi}$ with $D(1)\ne0$. One can use their least
common multiple since $R$ is a Laurent polynomial ring.
Put
\begin{equation}\label{eq:spnumer}
  Q_{J,\chi}=D/s_{J,\chi},\qquad
  U=\bigcup_{J,\chi}\operatorname{supp} Q_{J,\chi}
      \ \subset\Lambda .
\end{equation}
Here and below only $J\in\mathcal F$ are used. Evaluating
\eqref{eq:spcharacter} at the identity gives
$D=\sum_\chi d_\chi Q_{J,\chi}$ for each $J$.
In particular $\operatorname{supp}D\subseteq U$.
For an integral weight $L$, a subscript $L$ on a Laurent
polynomial means $z^\lambda\mapsto v^{L(\lambda)}$.
Write
\[
 V_L=\operatorname{span}_k\{(Q_{J,\chi})_L\}
    \subset k[v,v^{-1}],\qquad
 B_L=\{\deg f:0\ne f\in V_L\}.
\]
Equivalently, list the exponents in decreasing order
and take the pivot columns of the coefficient matrix.
These are precisely $B_L$, by row echelon form. In
particular $|B_L|=\dim_k V_L$. At a fixed $L$
one may choose a common denominator after specialization.
Changing the denominator multiplies every numerator
by the same rational function and translates the
pivot degrees by precisely the change of degree in
the denominator.

\begin{theorem}[Finite parabolic numerators]\label{th:spbound}
At every nonnegative integral weight under the hypotheses
of Theorem~\ref{th:torsion}, including its weaker version,
\begin{equation}\label{eq:spvalues}
 \deg D_L-2\ba_L(W)\ \subseteq\ B_L,\qquad
 |\ba_L(W)|\le\dim_k V_L\le c_{\rm tor}(W).
\end{equation}
The middle dimension is also the dimension over $k$ of
the span of the specialized inverse Schur elements in
$k(v)$. The upper bound by $c_{\rm tor}(W)$ holds
without any cell hypothesis.
\end{theorem}

\begin{proof}
For the traces of finite packets expressed in terms of inverse
parabolic Schur elements, compare \cite[round~18,
\texttt{main\_progress.md}, 14 November, 08:20 UTC, part~5]{TangNotes}.
Our argument uses the entire span and its pivot degrees.
The proof of~\eqref{eq:spvalues} uses only the ordinary cocenter
and finite parabolic matrix algebras. The completed cocenter gives
a separate proof of the upper bound on the dimension.
For a rational prime $p$ reduce at a prime of $k$ above
$p$ with residue field embedded in $\overline{\mathbb F}_p$.
Exclude finitely many primes so that all coefficients in
Section~\ref{sub:spchar} and~\eqref{eq:spnumer} reduce,
the specialization of the finite matrix maps at $z=1$
remains invertible and $D(1)$ remains nonzero.
In particular those matrix maps after specialization
at $L$ still split the corresponding finite algebras
over $K=\overline{\mathbb F}_p(v)$, since one can test
their determinants at $v=1$. Include among the determinants tested at $z=1$ that of the
combined map to $\bigoplus_\chi M_{d_\chi}(k)$ for each $J$.
It is nonzero by the split group algebra decomposition.
Thus the combined maps remain isomorphisms over $K$
after specialization, as is seen at $v=1$.
Here $K^p=\overline{\mathbb F}_p(v^p)$.
Denote reduction by a bar.

The argument of~\eqref{eq:fpimage} holds over $K$.
Choose the minimal representatives for the finite
order classes in finite standard parabolics.
Each is contained in $W_J$ for some $J\in\mathcal F$.
In characteristic $p$ the trace of a matrix raised to
the $p$th power is the $p$th power of its trace.
Applying~\eqref{eq:spcharacter} in that parabolic gives
\begin{equation}\label{eq:spimage}
 \overline{D_L}F_p(\HH_L\otimes K)=
    \sum_{J,\chi}K^p\,\overline{(Q_{J,\chi})_L}.
\end{equation}
Indeed the preceding argument gives inclusion from left
to right. For the reverse inclusion take a diagonal
matrix unit in the $\chi$-block of the finite algebra,
zero on its other blocks. It is its own $p$th power
and the standard trace restricts to the finite standard
trace. Since $F_p$ is Frobenius semilinear this suffices.

Choose $p>\max L(U)-\min L(U)$ and exclude the finitely many
primes at which a prefix of the ordered coefficient matrix
loses rank. The pivot columns are therefore unchanged.
Write $q_i$ for the reduced numerators. Given a nonzero
$\sum_i a_i q_i$ with $a_i\in K^p$, clear denominators by
a common nonzero polynomial in $v^p$. The resulting expression
is a finite sum $\sum_j v^{pj} f_j$, with each $f_j$ in the
$\overline{\mathbb F}_p$-span of the $q_i$. Its nonzero blocks
have disjoint, ordered supports in $pj+L(U)$. The last nonzero
block gives a degree in $B_L+p\Z$, and clearing denominators
changed the degree by a multiple of $p$. The same argument,
applied to a relation, shows that a basis of the reduced
numerator span stays independent over $K^p$.
Thus the dimension
in~\eqref{eq:spimage} over $K^p$ is exactly $\dim_k V_L$.
It is at most $c_{\rm tor}(W)$ by~\eqref{eq:fpimage}.

For $e\in\ba_L(W)$ take the element of
Lemma~\ref{lem:torlift}. As in the proof of
Theorem~\ref{th:torsion}, for every sufficiently large
$p$ the degree of its power trace is $-2e$.
Since $\deg\overline{D_L}=\deg D_L$ for these primes,
we get $\deg D_L-2e\in B_L+p\Z$ for arbitrarily
large primes. The set $B_L$ is finite, proving
\eqref{eq:spvalues}.
\end{proof}

There is a second proof of just the upper bound on the Schur span.
Embed $k(v)$ in $k((v^{-1}))$. Choose one diagonal matrix unit
in each split finite parabolic block and view it in the completed
Hecke algebra. By \cite[Theorem~7.5]{ZCoc}, the classes of these
idempotents in the continuous cocenter have rational span of
dimension at most $c_{\rm tor}(W)$. The standard trace is continuous
and takes these classes to the inverse Schur elements.
Their $k$-span has dimension at most the same bound.
Multiplication by the common nonzero denominator $D_L$
leaves that dimension unchanged.
\begin{example}\label{ex:spdihedral}
For $I_2(\infty)$ with weights $0<a<b$ take
$X=v^{2a}$, $Y=v^{2b}$. The two finite systems have
inverse Schur elements $1/(1+X),X/(1+X)$ and the
corresponding pair for $Y$. With $D_L=(1+X)(1+Y)$
the numerator space is spanned by $D_L,1+Y,1+X$.
Its pivot degrees are $2(a+b),2b,2a$, giving exactly
$0,a,b$. At $a=b>0$ the last two polynomials agree
and the dimension drops to two, while $c_{\rm tor}(W)$
remains three.
\end{example}

\begin{example}\label{ex:spfour}
The three cardinalities in~\eqref{eq:spvalues}
can all differ. In $I_2(4)$ give both letters
weight one, put $X=v^2$ and take
$D_L=(1+X)^2(1+X^2)$. The four linear characters
are specified by the two signs choosing $v$ or
$-v^{-1}$. For the last character use the trace
of the identity after computing the linear ones
by~\eqref{eq:spcharacter}.
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Character & $D_L/s_\chi$\\
\midrule
$+,+$ & $1$\\
$-,-$ & $X^4$\\
$+,-$ or $-,+$ & $X(1+X^2)/2$\\
Dimension two & $X(1+X)^2/2$\\
\bottomrule
\end{tabular}
\end{center}
For example the mixed one-dimensional Schur
element is $4+2(X+X^{-1})$. Subtracting the mixed
numerator from the last one gives $X^2$. The pivot
degrees in $v$ are $8,6,4,0$, so the candidates
are $0,1,2,4$. The dihedral formula gives precisely
$0,1,4$. Thus $|\ba_L(W)|=3$, $\dim_k V_L=4$ and
$c_{\rm tor}(W)=5$.
\end{example}

\section{Refinement under specialization}\label{sec:refine}

\subsection{Projecting a cell at a fixed value}\label{sub:column}
Fix a weak specialization $Y\to X$. Until
Section~\ref{sub:weakertransfer} we assume the integral
hypothesis on the zero sets of $Y$ and $X$.
We refer to $Y$ as the finer weight.
Use $\psi$ for the map of groups. At $e\in\Gamma_X$ write
\[
 Q_e=M_X^{\ge e}/M_X^{>e}=M[\ba_X=e],\qquad
       \bar b_w=p_{\{\ba_X=e\}}b_w\quad(\ba_X(w)=e).
\]
Both the $c$-vectors and the $\bar b$-vectors on this level
are bases by~\eqref{eq:height}. We use the same notation for
their images after extending scalars. In canonical coordinates
at $X$ the left action preserves each left cell on this level,
by the equal-value comparison. Right multiplication by $C_d^X$
for the distinguished element $d$ of a left cell $E$ gives
\begin{equation}\label{eq:rightproject}
           p_E=[v^e](\,\cdot\, n_d C_d^X)\quad\text{on }Q_e .
\end{equation}
This is the signed unit identity in the leading ring at $X$.
The projection commutes with the left action. Interchange the
sides for right cells. In particular the whole argument can
be performed at the single value $e$. For projections
constructed by descending through larger values see
\cite[Theorem~3.2 and Remark~3.7]{ZFinite} and
\cite[Proposition~6.1]{ZAffine}. Here the single-level
projection will give refinement itself.

For $b\in\Gamma_Y$ with $\psi b=e$, let
$U_{\ge b}$ be the span in $Q_e$ of the $\bar b_w$ with
$\ba_Y(w)\ge b$, and define $U_{>b}$ in the same way. These
are constant two-sided ideals on the level, since before taking
this level the corresponding spans are specializations of
two-sided ideals at $Y$. Their quotient, in the indicated
basis, has the specialized actions on the $Y$-level $b$.
In particular~\eqref{eq:rightproject} acts on this quotient.

An endomorphism is Bruhat triangular if the image of $t_w$ is supported on indices $z\le w$.
\begin{lemma}\label{lem:tri}
Identify $U_{\ge b}/U_{>b}$ as a lattice with the part $J_Y[b]$
of the leading ring at $b$, by $\bar b_w\mapsto t_w$. The
operator $P$ induced by $p_E$ is Bruhat triangular with
diagonal $1_E$. It commutes with every left multiplication
in $J_Y[b]$.
\end{lemma}
\begin{proof}
The first assertion follows by conjugating the coordinate
projection by the unitriangular transition on $Q_e$, then
restricting and passing to the quotient. For the second,
express $C_d^X$ as an integral linear combination of specialized
$Y$-basis elements. Its right action on the quotient, followed
by coefficient extraction, is a sum of right coefficient
operators at $Y$. On each vector only finitely many terms
contribute. By independent-parameter commutation these operators
commute with all left coefficient operators at $Y$, in
particular those of degree $b$ on the level. These last operators
include every left multiplication by a basis element of $J_Y[b]$.
\end{proof}

\begin{lemma}[Compression to one column]\label{lem:corner}
Let $D$ be a left cell in $J_Y[b]$ and $f=n_d t_d$ its
self-adjoint idempotent. Suppose that $P$ is a Bruhat triangular
endomorphism of the lattice $J_Y[b]$ commuting with all left
multiplications. If its diagonal entry at $d$ is $\delta$, then
\[
                    R_f P R_f=\delta R_f ,
\]
where $R$ denotes right multiplication.
\end{lemma}
\begin{proof}
For $A=R_f P R_f$ put $u=P(f)f$. Commutation with $L_f$,
left multiplication by $f$, gives $u=fuf$. For any $v$,
\[
              A(v)=P(vf)f=vP(f)f=vu .
\]
Consequently $R_{u-\delta f}$ is triangular, with diagonal
zero at $d$. The conjugate operator under inversion is
$L_{(u-\delta f)^*}$, also triangular with diagonal zero
there, since inversion preserves Bruhat order and fixes $d$.
Apply their product to $f$. The result
$(u-\delta f)^*(u-\delta f)$ has zero $t_d$-coefficient.
On $fJ_Y[b]f$ the leading trace is $n_d$ times this
coefficient, since $D$ contains just one distinguished
element. Therefore
\[
 0=\tau_J\big((u-\delta f)^*(u-\delta f)\big)
   =\sum_{x\in W} \big([t_x](u-\delta f)\big)^2 .
\]
It follows that $u=\delta f$. The proof
only uses finite supports, even in a nonunital leading ring.
\end{proof}

\begin{theorem}[Refinement under weak specialization]\label{th:refine}
Under the integral hypothesis on the two zero sets, each
left, right or two-sided $Y$-cell is contained in a single $X$-cell
on the same side.
\end{theorem}
\begin{proof}
Let $D$ be a left $Y$-cell of value $b$ and take $E$ to be
the left $X$-cell of its distinguished element $d$. Its value
is $\psi b$. In Lemma~\ref{lem:corner} use the operator of
Lemma~\ref{lem:tri}. Since $\delta=1$, comparison of all
diagonal entries on $D$ gives $D\subset E$. Apply inversion
and then take the equivalence generated by both sides.
\end{proof}

\subsection{Refinement without a distinguished selector}
\label{sub:weakertransfer}

We now separate the assumptions at the two weights.
For two-sided cells the coarser weight needs a
condition on multiplication in its leading ring,
and no P15. At the finer weight P15 suffices in
addition to the degree properties. For the one-sided
version there is a further test inside each
intersection with an inverse cell. It allows more
than one distinguished index.

At a column $D$ we use the following condition.
\begin{equation}\label{eq:corneroptions}
       B_D\ \text{is commutative}
       \qquad\text{or}\qquad
       S_D\ \text{is a Bruhat antichain}.
\end{equation}
In the second case the support is finite by Higman's
lemma. There is no finiteness assumption on the
support in the first case.

\begin{lemma}[Triangular endomorphisms]\label{lem:weakcorner}
Let $A$ be a Bruhat triangular rational endomorphism
of $J_e^\Q$ commuting with all left multiplications.
\begin{enumerate}
\item If it commutes with all right multiplications
as well, it is diagonal and its diagonal is constant
on each component of the joint multiplication graph.
\item If~\eqref{eq:corneroptions} holds at $D$, the
compression $p_D A p_D$ is a scalar times $p_D$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), the adjoint exists on the algebraic direct
sum. Indeed
\[
 \langle A x,y\rangle=\tau_J(A(y^* x))
                     =\langle x,(A(y^*))^*\rangle .
\]
Thus both the matrix and its transpose are triangular
in the same order, by invariance of Bruhat order
under inversion. The diagonal assertion follows by
commutation along each edge.

In (2) replace $A$ by its compression, still commuting
with left multiplication. It preserves each row. In
fact $t_z^*t_x=0$ for $z,x$ in different rows, and
therefore $[t_z]A(t_x)=\tau_J(A(t_z^*t_x))=0$.
In particular $A$ restricts to $B_D$.

First suppose $B_D$ commutative. The adjoint argument
in (1) on this algebra shows that the restriction
is diagonal and commutes with $*$. For arbitrary
$x,y$ in the column $D$, the products $y^*x,x^*y$
belong to $B_D$. Hence
\[
 \langle A x,y\rangle=\tau_J(A(y^*x))
                =\tau_J(A(x^*y))=\langle x,A y\rangle .
\]
Again the compression is diagonal, and commutation
along the edges in $D$ gives a single scalar.

Now suppose $S_D$ is an antichain. Write $n_z=\tau_J(t_z)$
on this set and let $\alpha_z$ be the diagonal entry
of $A$ at $z$. Put $u=A(f_D)\in B_D$. Then
$A(x)=A(xf_D)=xu$ on the whole level, since
$A=A p_D$. Thus $x\mapsto u^*x$ is also triangular
with diagonal at $z$ equal to $\alpha_{z^{-1}}$.
On the antichain no one supported index can receive
a contribution from another. Apply this both to
$A(f_D)$ and to $u^*u=u^* A(f_D)$. It gives
\[
 \sum_{z\in S_D} n_z^2\alpha_z^2
 \ \le\ \langle u,u\rangle
  =\sum_{z\in S_D} n_z^2\alpha_{z^{-1}}\alpha_z
 \ \le\ \sum_{z\in S_D} n_z^2\alpha_z^2 .
\]
The last inequality uses invariance under inversion.
Equality shows that $u$ is supported on $S_D$ and
that $\alpha_z=\alpha_{z^{-1}}$ on this support
set. In particular $u=u^*$. The compression is
self-adjoint, hence diagonal. Conclude as before.
\end{proof}

\begin{theorem}[Different hypotheses at the two weights]\label{th:weaktransfer}
Let $Y\to X$ be a weak specialization and $Y'$ the
refinement reversing the order on its kernel as
in Theorem~\ref{th:height}. Suppose
\begin{enumerate}
\item {\rm(T)} holds at $Y,Y'$ and {\rm(H4)} holds
at $Y$,
\item each $J_{X,e}^\Q=\Q\otimes J_X[e]$ is right
$s$-unital.
\end{enumerate}
Then every two-sided $Y$-cell is contained in one
two-sided $X$-cell. For
a left $Y$-cell $D$ satisfying~\eqref{eq:corneroptions}
at $Y$, the same containment holds on the left.
If all left $Y$-cells satisfy that test, refinement holds on both sides. In each
containment one may replace the target cell by
a component of the corresponding multiplication
graph at $X$.

It suffices to impose the conditions on the
leading rings and on the finer coefficient operators
over the primary level under consideration.
No assertion of uniqueness of a distinguished
element is required at either weight.
\end{theorem}
\begin{proof}
By Theorem~\ref{th:height} we have {\rm(T)} at $X$
and the common primary cuts. By
Proposition~\ref{prop:multgraph} all three $Y$-cell
relations are the corresponding leading components,
and comparisons at equal value there are equivalences.

Fix the primary level $Q_e$ of
Section~\ref{sub:column} and an $X$-cell $E$ on the
left or on both sides. Its projection $p_E$ on the
coordinate lattice is a sum of column projections
in the leading algebra at $X$, since cyclic symmetry
makes each column lie in a left cell. In particular
it commutes with the left regular action there.
For any finite list $v_i\in J_{X,e}^\Q$ take $u$
with $v_i u=v_i$ for every $i$. Then
\begin{equation}\label{eq:finproject}
                  p_E(v_i)=v_i p_E(u).
\end{equation}
This realizes $p_E$ on the list by a single rational
combination of the operators
$[v^e](\,\cdot\, C_z^X)$ on $Q_e$. In the two-sided
case it can similarly be realized on the left.
The involution gives left $s$-unitality.

For a two-sided lower set $I$ at $Y$ let $U(I)$ be the integral span in $Q_e$ of the
$\bar b_w$ with $w\in I$ of primary value $e$.
It is stable under the two families of coefficient
operators at $X$ by specialization. Equation~\eqref{eq:finproject}
implies its stability under $p_E$ over $\Q$, and
then over $\Z$, since $p_E$ is integral and $U(I)$
is spanned by part of a basis. Thus $p_E$ induces a
triangular operator on $U(I)/U(I')$ for nested such
sets.

Take first the quotient at a single $Y$-value $b$
over $e$. The induced map commutes with all left
multiplications in $J_Y[b]$ by the argument of
Lemma~\ref{lem:tri}. More explicitly, to check
commutation on a vector and its image under one
left multiplication, use lifts of these two vectors
as the list in~\eqref{eq:finproject}. On the quotient
the right operators used there are sums of right
coefficient operators at $Y$. They commute with the
left coefficients by {\rm(H4)}. For each input only
finitely many terms in a specialized coefficient
are nonzero. Commutation of the sum follows by using
the finite supports for both inputs. The same
argument gives right commutation when $E$ is
two-sided. The diagonal of the induced operator
is $1_E$ on its indices, by unitriangularity.
Now apply Lemma~\ref{lem:weakcorner}(1) in the
two-sided case and (2) for a column as in the
statement. Its diagonal is constant on the indicated
$Y$-cell. Varying $E$ proves containment.
The argument applies unchanged with $E$ a single
component of the left or joint multiplication graph
at $X$. Its projection still satisfies~\eqref{eq:finproject}
on the required side or sides. Each such component
is contained in an ordinary cell by cyclic symmetry.

\end{proof}

\begin{example}\label{ex:cornertests}
Here are two algebra examples explaining the scope
of the corner calculation. They concern the
hypotheses of the calculation, without asserting
that these rings occur as leading rings.

Let $g$ generate a cyclic group of order five and
put $u=g+g^{-1}-1$. In the integral group ring
$u^{-1}=g^2+g^{-2}-1$. One may take the direct
product of the cyclic group with the symmetric
group on three letters. Use the group basis, the
ordinary inversion and the product $x\cdot y=uxy$.
For the trace use the identity coefficient of
$u^{-1}x$. The basis is orthonormal and there
is one column, since the coefficient of the
ordinary group product in each new basis product
is $-1$. The unit is supported at three indices.
The P2 support rule fails, since $1\cdot g$ has
a term at $1$. With the extra factor the algebra
is noncommutative. A partial order making the
three indices incomparable gives the second
case of~\eqref{eq:corneroptions}.

For the other case use an infinite cyclic generator
$g$ with $u=1+g+g^{-1}$, and the same multiplication.
Set $\tau(g^i)=a_{|i|}$, where $a_0=1$, $a_1=0$
and $a_{i+1}=-a_i-a_{i-1}$ for $i\ge1$.
Then $\tau(ug^i)=\delta_{i0}$. Again the group
basis is orthonormal and there is one column.
This corner is commutative with infinite trace
support. It is not right $s$-unital, since a
right unit at the basis element $1$ would invert
$u$ in the ordinary Laurent ring.
\end{example}

\section{Finite arrangements from the number of values}\label{sec:fan}

We work first on the domain of nonnegative weights with a fixed
zero set $I$. For the next theorem it suffices that P1 and P4
hold on a dense set of integral directions in this domain, as
in Theorem~\ref{th:dense}. A \emph{level} means a nonempty
fibre of $\ba$, ordered here from larger to smaller values. The next result distinguishes
a bound on the number of values from a bound on the largest
value.

\begin{theorem}\label{th:fan}
For each positive integer $k$ there is a finite rational
arrangement controlling the first $k$ levels, or all levels if
there are fewer. On each facet their index sets are fixed,
their values are integral linear forms and their leading
multiplication tables are fixed. If also {\rm(H4)} holds at
the integral weights of this domain, the arrangement controls
all three cell partitions on those levels as well.
The following conditions are equivalent.
\begin{enumerate}
\item The number of distinct values of $\ba$ at integral weights
has a uniform finite bound.
\item At every ordered weight the set of values admits no
infinite strictly decreasing sequence.
\item A finite list $\mathcal V\subset\Lambda$ supplies all values
at integral weights, in the sense that
$\ba_L(W)\subseteq L(\mathcal V)$.
\item A single finite rational arrangement controls all levels
and their leading tables, with a finite list of values
on every facet.
\end{enumerate}
In {\rm(1)} and {\rm(3)} it is enough to test a dense set
of integral directions. Under {\rm(3)} the comparisons of
the forms in $\mathcal V$ suffice, together with the
coordinate signs. Section~\ref{sec:rigidity} will show
that a finite arrangement for the two-sided partition
alone already implies these conditions.
\end{theorem}

\subsection{Relations in the standard basis}\label{sub:relations}

A relatively open rational polyhedral cone $\mathcal C$ in the
domain will be specified by linear equalities and strict
inequalities. We use the same letter for ordered weights
satisfying these tests. Write $\Lambda_{\mathcal C}$ for
$\Lambda$ modulo the forms vanishing identically on $\mathcal C$.
This is a free abelian group, since the subgroup of such forms
is saturated. Call a weight generic here if its induced map on
$\Lambda_{\mathcal C}$ is injective. We may view such a weight
as an order on $\Lambda_{\mathcal C}$.

Suppose the first $j$ levels have fixed index sets and values
given by fixed forms throughout $\mathcal C$. Write $U$ for
their union, taking $U=\varnothing$ for $j=0$. In the ideal
they span, each $z\in U$ has a unique representative of the form
\begin{equation}\label{eq:reducedrel}
        r_z^L=T_z+\sum_{\substack{y<z\\ y\notin U}}
                      q^L_{yz} T_y .
\end{equation}
Indeed, eliminate lower indices in $U$ from $C_z^L$ using the
unitriangular transition. All corrections have strictly
negative exponents. Prescribing the coordinates on $U$ is an
isomorphism on the ideal.

For a separated character cut in type $B$ compare
\cite[round~8, \texttt{p15\_mechanism.md}, \S4.1, (4.5)]{TangNotes}.
Here the quotient is attached to prescribed degree levels and the
argument applies in finite rank.
\begin{lemma}\label{lem:universal}
The relations~\eqref{eq:reducedrel} and the products of the
surviving standard basis in the quotient come from single
expressions over $\Z[\Lambda_{\mathcal C}]$, valid for every
weight in $\mathcal C$.
\end{lemma}
\begin{proof}
Fix $z$ and take two generic orders. By Lemma~\ref{lem:sign}
the comparison of the two expressions requires only finitely
many tests. We can replace each order by a generic real weight
giving the same result in the full group ring. Indeed the
strict tests are feasible on an open subset of the real span
of the cone, and the countably many proper rational hyperplanes
can be avoided there. The zero-dimensional case is immediate.

Join these real points by a segment. There are only finitely
many changes in the tests along it. At a change let $\chi$
be the intervening real weight. Use the two endpoints as
secondary weights after $\chi$. These two lexicographic orders
are generic and give the test results on the two open sides.
Their projections of the first $j$ levels give precisely
the first $j$ levels at $\chi$, with all later values strictly
smaller, by Theorem~\ref{th:height}. For $j>0$ use the last
of these $j$ values as cut in Theorem~\ref{th:relative}.
The two ideals thus agree over the full group ring. The
prescribed standard coordinates in~\eqref{eq:reducedrel}
force the two expressions to coincide. Repetition proves
the assertion for generic orders.

At an arbitrary $L$ refine by a generic secondary weight.
Theorem~\ref{th:height} identifies the specialization of the
ideal with the required ideal at $L$. Uniqueness again gives
the formula. The quotient has basis the images of $T_y$ for
$y\notin U$, and reducing a product by these monic relations
gives the last assertion.
\end{proof}

\subsection{The next largest value}\label{sub:next}

We give the argument with all output indices present at once.
Assume that the complement of $U$ is nonempty. Consider
the set $\mathcal B\subset\Lambda_{\mathcal C}$ of exponents
occurring with nonzero coefficients in \emph{any} product
of the surviving standard basis, using Lemma~\ref{lem:universal}.
This set is nonempty since the quotient is a nonzero unital
algebra. There is an integral linear form $\rho$ bounding all
these exponents on the closed real cone. In fact take
$\rho=N\sum_{\sigma\in\bar S}\sigma$, with $N$ a bound for
the number of folds. At a generic real weight the canonical
product bound of Proposition~\ref{prop:top} passes to the
quotient, and the two triangular changes on the surviving
indices have all exponents at most zero. Thus the bound holds
at every generic real weight and extends to the closed cone.

\begin{lemma}\label{lem:max}
The set $\mathcal B$ has a finite subset $\mathcal B_0$ such
that each other exponent is strictly smaller than some member
of $\mathcal B_0$ throughout $\mathcal C$, also at ordered
weights.
\end{lemma}
\begin{proof}
Choose integral generators $\lambda_1,\ldots,\lambda_m$ of the
rays of the closed real cone. It is pointed, as it is contained
in a nonnegative orthant. The vectors
\[
 \left(\lambda_i(\rho-\beta)\right)_{1\le i\le m},
                         \qquad \beta\in\mathcal B,
\]
are nonnegative integral and determine $\beta$ in
$\Lambda_{\mathcal C}$. The componentwise minimal vectors are
finite in number by Dickson's lemma \cite{Dickson}. Every vector
dominates a minimal one. If they differ, the corresponding
inequality of forms is strict on the relative interior, since
a nonnegative linear functional vanishing there vanishes
identically on the cone. Lemma~\ref{lem:sign} gives the same
strict comparison at ordered weights. For a point cone the
lattice is zero and the assertion is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:fan}]
Subdivide by comparisons in $\mathcal B_0$. On a piece with
unique largest exponent $\beta$ there is no cancellation at
this exponent under specialization. All other exponents are
strictly smaller. As in Proposition~\ref{prop:top}, the table
at this exponent is unchanged on passing to the surviving
canonical basis. Its nonzero output indices are precisely the
next level. For a remaining $z$, choose $u$ with $D_L(z,u)\ne0$ by
Lemma~\ref{lem:weaksigns}. Then
$\gamma_{z^{-1},z,u^{-1}}=\gamma_{z,u^{-1},z^{-1}}\ne0$.
Thus $C_zC_{u^{-1}}$ has output $z$ at its own value,
and the two inputs survive by leading support.
Thus $\beta$ realizes the largest remaining value, and every
index at that value occurs in the table.

When (H4) holds at integral weights, it transfers to
ordered weights by finite tests. For any two coefficient
operators on a given level one needs only the finitely
many outputs of the two successive actions and their
values as in Lemma~\ref{lem:weaksigns}. The table thus
determines the three partitions there by
Proposition~\ref{prop:multgraph}. If several distinct exponents of $\mathcal B_0$
tie for largest, the piece is of strictly lower dimension.
Repeat Lemmas~\ref{lem:universal} and~\ref{lem:max} there
with the same $U$, now in the smaller lattice. This accounts
for all possible coefficient cancellations at a tie.
Induction on dimension gives a finite subdivision for one
more level. Starting at $j=0$ proves the assertion for each
$k$. Taking all hyperplanes used in these subdivisions gives
a single arrangement.

A uniform bound in {\rm(1)}, even if given just on a
dense set of directions, holds also for ordered weights.
First take an order injective on the lattice with the
fixed zero coordinates killed. The finite tests for more
distinct values would specify a nonempty open cone meeting
the dense set, by Lemmas~\ref{lem:sign} and~\ref{lem:weaksigns}.
For an arbitrary weight use an injective lexicographic lift
and project by Theorem~\ref{th:height}. The same argument
applies to a finite list in {\rm(3)}, by testing a single
index whose value is outside the list. Thus {\rm(1)}
implies {\rm(2)}.
For the converse, suppose the bound fails. The successive
subdivisions just constructed give a finitely branching tree.
At each step choose a child on which arbitrarily many levels
still occur. The combined sign tests along this infinite
branch have a common ordered realization. To see this,
choose an integral point after each step, enumerate the
countable lattice $\Lambda$, and take a diagonal subsequence
with eventually constant sign on each element. The zero
signs form a subgroup. The positive signs define a total
order on the quotient, by closure under addition and
invariance under translation by zero signs. This weight
has a strictly decreasing infinite list of levels, giving
the required contradiction. A bound in {\rm(1)} gives
{\rm(4)} by the first assertion. Taking the union of the
lists gives {\rm(3)}, which implies {\rm(1)}.

To prove the assertion about a specified list $\mathcal V$,
first note that it works for ordered weights by finite tests.
On a facet of its comparisons fix $w$. Its value is represented
by a unique class of forms in $\mathcal V$ modulo equality
on the facet. This class is constant. Indeed on a segment
between two integral points of the facet the value is determined
by finite tests by Lemma~\ref{lem:weaksigns}. At each change take
the intervening point as primary and the endpoints as secondary
weights. Theorem~\ref{th:height} identifies the limits from
both sides with the intervening value. Distinct classes of
forms cannot meet there. Arbitrary ordered points reduce to
integral ones by the same finite tests. With all level sets
now fixed, apply Lemma~\ref{lem:universal} before each level.
Every exponent of every quotient product is bounded above by
the prescribed next form, by testing at generic real points.
Equality at an interior point forces equality in
$\Lambda_{\mathcal C}$, again by Lemma~\ref{lem:sign} and
linearity. Thus the leading tables, and with (H4) the
partitions, are constant without extra subdivisions.

\end{proof}

\begin{corollary}\label{cor:finsource}
Under the density assumption above, suppose that
for every integral weight each two-sided cell
contains a member of a fixed finite subset of $W$. Then the
conclusions of Theorem~\ref{th:fan}{\rm(4)} hold. In particular
this applies if Lusztig's conjecture on intersection with
finite standard parabolics \cite[\S13.12]{LusztigBook} holds for
the weights in question.
\end{corollary}
\begin{proof}
The size of the subset bounds the number of levels. For the
last assertion take the union of the finite standard parabolics.
Alternatively the detecting products on this finite subset
supply a list for {\rm(3)}.
\end{proof}

\begin{example}\label{ex:box}
A bound on the largest degree has a different use from a
bound on the number of degrees. For instance the interval
$[0,(1,0)]$ in lexicographically ordered $\Z^2$ contains
the infinite decreasing sequence $(1,-n)$ for $n\ge0$.
The use of Dickson's lemma concerns the order defined by
\emph{all} weights of a cone. In the two-dimensional positive
orthant, if $\rho=3s+2t$, the exponents $2s$, $s+t$ and
$2s-nt$ for $n\ge1$ give the vectors $(1,2)$, $(2,1)$ and
$(1,2+n)$. Only the first two vectors can be minimal.
\end{example}

\begin{corollary}\label{cor:allfaces}
Assume P1 and P4 on a dense set of strictly positive
integral directions. A finite list as in
Theorem~\ref{th:fan}{\rm(3)} on such a dense set suffices
on the entire nonnegative orthant. If {\rm(H4)} holds at
nonnegative integral weights, the arrangement of comparisons,
completed by coordinates and sign changes, satisfies
Conjecture~A{\rm(a)}. Under the full integral hypothesis
on every zero set, the refinement inclusion in A{\rm(b)}
also holds, even for arbitrary incident facets.
\end{corollary}
\begin{proof}
For $X$ on a coordinate face take the lexicographic lift
$(X,L)$ with $L$ strictly positive. Use the list there and
project by Theorem~\ref{th:height}. Apply
Theorem~\ref{th:fan} on each zero set, using
Theorem~\ref{th:dense}. For the assertion under the full
hypothesis take incident $X,Y$ with $X$ on the smaller
face. The lift $(X,Y)$ lies on the
facet of $Y$ and specializes weakly to $X$. Apply
Theorem~\ref{th:refine}. The sign changes in
Section~\ref{sub:weight} reduce the signed statement to
this case. The translations at $X$ preserve its cells by
Section~\ref{sub:zero}.
\end{proof}

\subsection{An arrangement from the finite character tables}
\label{sub:sparr}

Use the polynomials $D,Q_{J,\chi}$ and their support set
$U$ from~\eqref{eq:spnumer}.

We use supports of numerators for inverse Schur elements and the
pivot degrees of their span. Compare \cite{ChlDegree} for degrees
and valuations of individual Schur elements in the description of
Rouquier families.
\roomfor{5}
\begin{corollary}\label{cor:sparr}
Assume the hypotheses of Theorem~\ref{th:torsion},
allowing its weaker version, on a dense set of strictly
positive integral directions. For every nonnegative
ordered weight $L$ put
\[
    m_D(L)=\max_{\delta\in\operatorname{supp} D}
           L(\delta).
\]
Then, for every $w\in W$,
\begin{equation}\label{eq:spforms}
 2\ba_L(w)=m_D(L)-L(\mu)\quad\text{for some }\mu\in U.
\end{equation}
There are at most $\dim_k\operatorname{span}_k\{Q_{J,\chi}\}$
levels. More precisely, suppose the hypotheses of
Theorem~\ref{th:torsion} hold at all nonnegative
integral weights with the zero set of $L$. Define
$D_L,V_L,B_L$ as in Section~\ref{sub:sptrace}, now
in $k[\Gamma_L]$, using the given order of exponents.
Then
\begin{equation}\label{eq:spordered}
  \deg D_L-2\ba_L(W)\subseteq B_L,\qquad
  |\ba_L(W)|\le\dim_k V_L\le c_{\rm tor}(W).
\end{equation}

Here $m_D(L)$ is computed before collecting equal exponents.
It may exceed $\deg D_L$. The inclusion involving $B_L$
uses the collected matrix and the stronger hypothesis on the
specified zero set.
On the whole nonnegative domain the comparisons
\begin{equation}\label{eq:sparr}
  \mu-\nu,\qquad \mu,\nu\in U,\quad\mu\ne\nu ,
\end{equation}
together with the coordinate signs suffice for the
conclusions of Theorem~\ref{th:fan}{\rm(4)}. If {\rm(H4)}
holds at integral weights on that domain they also
give A{\rm(a)} there. Add the sign images of these
comparisons for the signed statement.
\end{corollary}

\begin{proof}
We have {\rm(T)} and exact specialization by
Theorem~\ref{th:dense}. At an injective positive ordered
weight all comparisons between distinct forms of $U$ are
strict. Include them in the finite tests of
Lemma~\ref{lem:weaksigns} for $w$. Their realizations
on the dense set have $\deg D_L=m_D(L)$, and
Theorem~\ref{th:spbound} gives~\eqref{eq:spforms}.
Indeed a failure of the formula would persist after
adding the finitely many strict tests against $U$.
By injectivity, if $\delta$ realizes $m_D(L)$ in
this formula then $\delta-\mu\in2\Lambda$.
Lift any nonnegative ordered weight lexicographically
by an injective positive secondary weight. Projecting
by Theorem~\ref{th:height} gives~\eqref{eq:spforms},
including the divisibility for the chosen pair.
This works even when several monomials of $D$ coalesce.
The same tests for a finite list of indices, followed
by projection, transfer the asserted bound on the
number of levels from~\eqref{eq:spvalues}.

For~\eqref{eq:spordered} keep all signs, including
equalities, on $U-U$. The coefficient matrix obtained
by collecting equal exponents is then fixed, with its
column order, so the pivots and the leading column
of $D_L$ are fixed as well. The latter exists since
$D(1)\ne0$. Apply Lemma~\ref{lem:sign} to these tests,
the coordinate signs, the tests for $w$ in
Lemma~\ref{lem:weaksigns} and the comparisons of twice
its value with every difference of exponents in $U$.
At the resulting integral realization use
Theorem~\ref{th:spbound}. Each membership and the
dimension bound transfer back, giving~\eqref{eq:spordered}.

On a facet of~\eqref{eq:sparr} choose the same injective
positive secondary weight for all lifts. This fixes a
single maximizer $\delta$ for $D$ on the lifted facet.
Thus the integral forms $(\delta-\mu)/2$ with $\mu\in U$
and $\delta-\mu\in2\Lambda$ supply all values on the
original facet. Their comparisons are constant there
since the common shift cancels.
The last paragraph of the proof of
Theorem~\ref{th:fan} applies on that facet. This gives
the assertion without comparing differences from
different facets.
\end{proof}

If the density assumption is given only in a coordinate
face, apply the same construction in the quotient of
$\Lambda$ by the coordinates fixed at zero. Set the
corresponding variables equal to one in the finite
character tables before forming the supports. All the
Schur elements remain nonzero by their evaluation at
$z=1$.

\roomfor{5}
\begin{remark}\label{rem:spbox}
An explicit larger list can be given using only the
finite parabolic types and their longest words. For
$i\in\bar S$ let $m_i(w)$ count the occurrences of
that class in a reduced word, and put
\[
  b_i=2\sum_{J\in\mathcal F}
      |\operatorname{Irr}(W_J)|\,m_i(w_J).
\]
Use $D=\prod_{J,\chi}s_{J,\chi}$. Every $\mu\in U$
satisfies $|\mu_i|\le b_i$, so the comparisons have
coefficients bounded by $2b_i$ in coordinate $i$.
The integral value forms have coefficients bounded by
$b_i$.

Indeed specialize the variables $z_i$ to arbitrary
positive reals. In the standard basis left multiplication
by $T_s$ is symmetric, with eigenvalues $z_{[s]}$ and
$-z_{[s]}^{-1}$. The matrix of $T_w$ in any of the
specialized representations satisfies the characteristic
polynomial of its left regular action, by faithfulness
of that action before applying the representation.
Consequently
\[
 |\chi(T_w)|\le d_\chi
   \prod_i\max(z_i,z_i^{-1})^{m_i(w)} .
\]
Taking the remaining variables generic and letting
$z_i$ tend to zero or infinity bounds the exponents of
$z_i$ in this character by $m_i(w)$ in absolute value.
Each $w\in W_J$ is a prefix of $w_J$. Apply
\eqref{eq:spcharacter} and add the resulting bounds
in the product defining each numerator.
\end{remark}

\section{Linearity and constancy of cells}\label{sec:rigidity}

We assume P1 and P4 on a dense set of integral directions
in the ambient nonnegative coordinate face under consideration,
after changing signs if necessary. By Theorem~\ref{th:dense}
we have {\rm(T)} and the comparison of degrees and cuts
there. Unless specified otherwise, we also assume
{\rm(H4)} at the integral weights of the domain,
hence at its ordered weights by the finite tests in
Theorem~\ref{th:fan}. We specify below the steps for
which this additional hypothesis can be omitted.
The next result concerns an entire relatively open rational
polyhedral cone, with the convention of
Section~\ref{sub:relations}. The cone need not be a facet of
an arrangement already known to control the cells. A function
of the weight on the cone is called linear if it is evaluation
of one form in $\Lambda$.

\begin{theorem}\label{th:rigidity}
Let $\mathcal C$ be such a cone with fixed coordinate signs.
The following conditions on $\mathcal C$ are equivalent.
\begin{enumerate}
\item The two-sided partition is constant.
\item For each $w\in W$ the function $L\mapsto\ba_L(w)$ is
linear.
\item The leading multiplication table, the leading trace and all
three cell partitions are constant.
\end{enumerate}
In particular the first condition implies that a finite
list of forms supplies all the values on $\mathcal C$.
There is no restriction on the number of cells.
Without {\rm(H4)}, condition {\rm(1)} still implies
{\rm(2)} and the finiteness assertion, and {\rm(2)}
still implies constancy of the leading table and the leading trace.
\end{theorem}

To prove the theorem we compare two opposite perturbations
of one weight, retaining the variables of the perturbation.
A useful point is that a trace pairing on one primary level
has a common orthonormal basis for the two perturbations.
In proving {\rm(1)} implies {\rm(2)} we will also have to
identify the smaller ideals inside this level.

\subsection{The algebra of one primary value}\label{sub:primaryalgebra}

Let $X$ be a weight and let $\eta$ be a second homomorphism
on $\Lambda$ with values in an ordered group. Take the
lexicographic orders
\[
           Y=(X,\eta),\qquad Z=(X,-\eta).
\]
We identify the exponent lattices by using for both the
image $\Lambda'$ of $(X,\eta)$ and reversing the order on
the kernel $K$ of the first projection $\chi$ for $Z$.
Thus the underlying simple weights in $\Lambda'$ are the
same. Put $B=\Z[K]$ and use the $Y$-order on $K$ unless
specified otherwise. Write $\deg_+$ and $\deg_-$ for the
largest and smallest exponent in this order, respectively.
We use {\rm(T)} and the comparison of
Theorem~\ref{th:height} for $X,Y,Z$. Until the
recovery of the partitions in
Proposition~\ref{prop:slopeconverse} no {\rm(H4)}
is needed. At fixed coordinate signs the weights can be made
nonnegative by one sign change. Later we also use the
signed comparison at a coordinate face. In that situation
use a sign change separately for each map to $X$, choosing
the signs on the zero coordinates of $X$ freely.

Fix a value $e$ of $\ba_X$, choose a lift $\xi\in\Lambda'$
of $e$ and put $V=\{w:\ba_X(w)=e\}$. In this subsection
and the next two use $R$ for the $B$-lattice obtained by
taking the cut at $e$ in~\eqref{eq:relative} modulo the
strict cut. Write $c_w^Y,c_w^Z$ for its two bases, indexed
by $w\in V$. They are related by a Bruhat unitriangular
matrix over $B$ fixed entrywise by bar. Set
\begin{equation}\label{eq:secondary}
   k_w=\ba_Y(w)-\xi,\qquad l_w=\ba_Z(w)-\xi\qquad(w\in V).
\end{equation}
Here $l_w$ is written in the \emph{common} lattice, so the
order used in computing $\ba_Z$ takes the smallest secondary
exponent.

Use the algebra on this level after extending scalars to
$\Z[\Lambda']$. On $R$ put
\begin{equation}\label{eq:primaryproduct}
   u\circ u'=v^{-\xi}P_e(uu'),\qquad
   \sigma(u)=v^\xi P_{-e}\tau(u),\qquad
   g(u,u')=\sigma(u^*\circ u').
\end{equation}
In this formula $v^\xi$ denotes a monomial. For the product
extraction take coordinates in either of the two bases.
The transition has primary degree zero. For the functional
use any representative in the weak cut, since terms in the
strict cut have trace of primary degree less than $-e$.
All three definitions are therefore independent of choices
of coordinates or representatives.

The multiplication is associative by taking primary degree
$2e$ in associativity, and $*$ remains an anti-involution.
The pairing $g$ is symmetric and $B$-bilinear since
$\sigma(u^*)=\sigma(u)$. At augmentation $B\to\Z$ the
algebra is $J_X[e]$ and $\sigma$ is its leading trace.
Indeed, primary coefficient extraction followed by
augmentation adds exactly the terms contributing to the
specified exponent at $X$. Theorem~\ref{th:height} identifies
the specialized cuts and~\eqref{eq:trans} identifies the
specialized bases with unitriangular bases in $J_X[e]$.
The pairing there has the $t_w$ as an orthonormal basis.

For every $x,y,w\in V$ we have
\begin{align}
 \deg_+[c_w^Y](c_x^Y\circ c_y^Y)&\le k_w,&
 \deg_+\sigma(c_w^Y)&\le-k_w,\label{eq:high}\\
 \deg_-[c_w^Z](c_x^Z\circ c_y^Z)&\ge l_w,&
 \deg_-\sigma(c_w^Z)&\ge-l_w. \label{eq:low}
\end{align}
An inequality for a zero polynomial is vacuous. At the
indicated exponents the coefficients are exactly the
respective leading products and leading traces. In
particular the Gram matrix of $g$ in the $Y$-basis is
the identity plus terms of strictly negative exponent,
by~\eqref{eq:weakorth}. In the $Z$-basis it is the identity plus
terms of strictly positive exponent.

\begin{lemma}\label{lem:orthogonal}
There is a unique $g$-orthonormal basis $o_w$ which is
Bruhat unitriangular in $c_w^Y$. Its lower coefficients
have strictly negative exponents in that basis and
strictly positive exponents in the $Z$-basis. It specializes
to $t_w$ at augmentation. The construction and the two
coefficient bounds work also on any subset whose two
indicated spans agree over $B$. On such a subset the
specialization assertion holds if the specialized span
is the coordinate span of the subset.
\end{lemma}
\begin{proof}
On a finite lower Bruhat ideal of the index set the two
Gram determinants are the same, since the transition
has determinant one. One determinant is $1$ plus strictly
negative powers, the other $1$ plus strictly positive powers.
Hence both are $1$. Orthogonalize each vector against
the vectors below it. More explicitly, induct on length
and subtract the orthogonal projection onto the finite
strict lower ideal. The square norm of the result is $1$
by the quotient of the two determinants. For two
incomparable indices, the pairing of the resulting vectors
is strictly negative in exponent in the first basis and
strictly positive in the second, hence zero. To spell out
the induction, the strict lower vectors are already
orthonormal, the original vectors differ by a vector in
their span, and the two subtractions therefore give the
same vector. The Gram estimates give the two assertions
about the lower coefficients. This also proves
orthogonality to all earlier incomparable vectors.
Uniqueness follows by the same induction.

For the full set, or whenever the specialized span
is the indicated coordinate span, the
specialization is the unique unitriangular orthonormal
basis in the indicated $t$-coordinates, hence equals
$t_w$.
\end{proof}

\subsection{When the two-sided cells do not change}\label{sub:primaryideals}

Assume in this subsection that the two-sided cells on $V$
are the same for $X,Y,Z$. By a lower set on $V$ we mean a
two-sided lower set for the restricted preorder at the
specified weight. Every comparison between indices in $V$
stays in $V$, by the monotonicity of the primary value.
For a $Y$-lower set $I$ put
$R_Y(I)=\bigoplus_{w\in I}B c_w^Y$ and use similar notation
at $Z$. These are ideals for $\circ$ and, after scalar
extension, are stable under both ordinary Hecke actions on
the primary level.

\begin{lemma}\label{lem:commonideals}
The lower sets on $V$ for $Y$ and $Z$ coincide. For every
such set $I$ one has $R_Y(I)=R_Z(I)$. This holds also
for any two orders on the same lattice refining $X$, with
the same two-sided partition on $V$ at all three weights.
\end{lemma}
\begin{proof}
For arbitrary refining orders use the same primary quotient
by Theorem~\ref{th:relative}. The product $\circ$, its
specialization to $J_X[e]$ and the $Y$-bound
\eqref{eq:high} are unchanged. We need the upper bound
in each order separately, with no relation between their
orders on $K$.

Under augmentation the image of $R_Y(I)$ in $J_X[e]$
is exactly the coordinate span of $I$. Indeed this image
is an ideal with a triangular basis of leading indices $I$.
The set $I$ is a union of two-sided $X$-cells. If $u$
lies in the image and $v$ is its part outside $I$, then
$uv^*=vv^*$ by leading support. This product lies in the
image and is supported outside $I$. It must be zero by
the maximal Bruhat indices in the triangular basis.
Applying~\eqref{eq:weakorth} gives $v=0$. Triangular
elimination proves the assertion. The same applies at $Z$.

Fix a $Z$-lower set $J$ and a common cell $D$ disjoint
from $J$. Let $I$ be the weak lower set of $D$ at $Y$,
$I'=I\setminus D$. We claim that
\begin{equation}\label{eq:intersection}
             R_Y(I)\cap R_Z(J)\ \subseteq\ R_Y(I').
\end{equation}
First map $B$ into $\Z[t,t^{-1}]$ by any integral
functional on $K$. Work with the corresponding spans
in the extended free module. At $t=1$ any vector in
the intersection maps into the coordinate span of
$I'\cap J$. Suppose some vector $u$ in the intersection
has nonzero image in the free section $R_Y(I)/R_Y(I')$.
Choose one for which the order $a$ of divisibility of this
image by $t-1$ is least. Necessarily $a\ge1$. After division
by $(t-1)^a$ its image at $t=1$ is a nonzero vector $v$ on
$D$. Choose a lift $v'$ of $v^*$ in the full lattice.

Indeed, the weak and strict spans specialize to the coordinate
spans on $I$ and $I'$, respectively, by the preceding argument.
Their specialized quotient is therefore the coordinate space on $D$.
The cell $D$ is stable under inversion, since $t_x^*t_x\ne0$
and leading support connects $x$ with $x^{-1}$.
It follows that $vv^*$ is supported on $D$, and its trace is the
positive squared norm of $v$. Thus it is nonzero in this quotient.
The vector $u\circ v'$ is in the intersection and vanishes at
$t=1$, by the disjoint two-sided supports there. Its image in the
section has order exactly $a$ by the preceding nonvanishing. Both
spans are direct summands separately, so division by $t-1$ stays in
each. This contradicts minimality. The argument concerns the
intersection after
the substitution and does not require
intersections to commute with base change. A nonzero
coefficient over $B$ stays nonzero under some integral
functional, by separating its finite set of exponents.
This proves~\eqref{eq:intersection}.

Express $R_Z(J)$ in the $Y$-basis and eliminate all
lower indices in $J$ in each column. The resulting
basis has the form
\[
              r_j=c_j^Y+\sum_{x\notin J}m_{xj}c_x^Y,
             \qquad j\in J,\qquad \overline{m_{xj}}=m_{xj}.
\]
Bar invariance follows from the transition matrix.
If a correction occurs, let $M$ be the largest exponent
in the corrections of this column, so $M\ge0$. Take $x$
at which it occurs and let $D$ be its two-sided cell.
Let $u$ be the nonzero vector of coefficients at $M$
on $D$, in the leading ring at $Y$. Use the coordinates
of $u^*$ as constant coefficients in the $Y$-basis to
obtain a vector $u'$. Then
\[
                u'\circ r_j\in R_Y(I)\cap R_Z(J)
\]
for the weak lower set $I$ of $D$. Its coefficient vector
on $D$ at $k_x+M$ is $u^*u\ne0$ by~\eqref{eq:high} and
\eqref{eq:weakorth}. Indeed, leading support excludes
inputs outside $D$, including the leading index $j$
when $M=0$. This contradicts
\eqref{eq:intersection}. Thus $R_Z(J)=R_Y(J)$.
Stability under the ordinary actions now makes $J$ a
$Y$-lower set, since a nonzero coefficient on this level
is an arrow for the restricted preorder. Interchange
$Y,Z$ to finish.
\end{proof}

\begin{proposition}\label{prop:slopesequal}
If the two-sided partitions on $V$ agree at $X,Y,Z$, then
$k_w=l_w$ for every $w\in V$.
\end{proposition}
\begin{proof}
For a common two-sided cell $D$ take its weak and strict
lower sets $I,I'$ on $V$. They are common by
Lemma~\ref{lem:commonideals}. Write $k,l$ for the two
secondary values on $D$. Construct the orthonormal basis
of Lemma~\ref{lem:orthogonal} on the common span of $I$.
For $w\in D$ we have
\[
                    \deg_+\sigma(o_w)\le-k,\qquad
                    \deg_-\sigma(o_w)\ge-l .
\]
Indeed every index in $I$ has $k_x\ge k$ and $l_x\le l$.
By Lemma~\ref{lem:weaksigns} there is a distinguished
element in $D$ at $Y$. At that element the first bound
is attained, by strict negativity of the corrections.
Hence $k\le l$.

In the quotient by the common span of $I'$, the images
of the $o_w$ for $w\in D$ form a basis. In either set
of coordinates this follows by just dropping the terms
in $I'$ from each of these columns. On this quotient the
$Y$-table of $\circ$ has largest exponent $k$, since
a nonzero leading product within $D$ exists by
\eqref{eq:weakorth}.
The change to the images of the $o_w$ and its inverse
have strictly negative off-diagonal exponents, so the
largest exponent and the table there are unchanged.
By the $Z$-calculation the smallest exponent is $l$.
Thus $l\le k$. This argument uses the functional on
the weak ideal and the product on its quotient. It
requires no trace on the quotient.
\end{proof}

\subsection{The converse comparison}\label{sub:primaryconverse}

\begin{proposition}\label{prop:slopeconverse}
Suppose $k_w=l_w$ for every $w\in V$. Then the leading
multiplication tables and leading traces on $V$ agree at $X,Y,Z$.
If {\rm(H4)} also
holds at the three weights, all three partitions agree
on $V$.
\end{proposition}
\begin{proof}
For each threshold $r$ in the secondary group consider
the two spans
\[
             R_Y(k_w\ge r),\qquad R_Z(l_w<r).
\]
They are two-sided ideals for $\circ$, stable under $*$.
Their leading index sets are complementary, so they give
a direct sum decomposition of $R$ by triangularity.
Their products in either order are zero. Thus they are
orthogonal for $g$. The common basis $o_w$ of the full
level respects this decomposition. Indeed, take as initial
basis the indicated $Y$-columns on the first subset and
$Z$-columns on the second. It is unitriangular. At each
index subtracting its orthogonal projection to the strict
lower Bruhat ideal gives the same $o_w$ as before, and
the vectors in the opposite summand contribute nothing.
The argument applies also with a strict first cut and
a weak second cut.

For the trace fix $k_w=l_w=r$. The preceding decompositions put
$o_w$ in the weak $Y$-cut $k\ge r$ and the weak $Z$-cut $l\le r$.
By~\eqref{eq:high}, \eqref{eq:low} and Lemma~\ref{lem:orthogonal},
\[
                \deg_+\sigma(o_w)\le-r,\qquad
                \deg_-\sigma(o_w)\ge-r
\]
whenever $\sigma(o_w)\ne0$. In the $Y$-basis a lower correction
has strictly negative exponent and its trace has exponents at
most $-r$. In the $Z$-basis a correction has strictly positive
exponent and its trace has exponents at least $-r$. Hence in either
basis the coefficient of $v^{-r}$ is precisely the respective
leading trace at $w$. The two bounds leave no other exponent.
Augmentation gives the trace at $X$, even if the coefficient is zero.
Consequently the spans of the $o_w$ with a fixed $k_w=r$
are themselves ideals, as intersections of these cuts.
They identify with the quotients at that value on either
side. In the $Y$-calculation the product on such an ideal
has all exponents at most $r$, with coefficient at $r$
the $Y$-leading table. In the $Z$-calculation they are
at least $r$, with coefficient the $Z$-leading table.
Both statements follow by dropping terms in the strict
cut as in Proposition~\ref{prop:slopesequal}. Hence the
products within the ideal are single monomials times
the common table, with zero products across the ideals.
At augmentation $o_w$ goes to $t_w$, so the common table
is also the table at $X$. Under {\rm(H4)} its support
recovers left and right cells and their join by
Proposition~\ref{prop:multgraph}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rigidity}]
Change signs to work in the nonnegative orthant.
Suppose first that the two-sided partition is fixed.
On the real cone take a segment and a fixed index $w$.
Lemma~\ref{lem:weaksigns} gives finitely many tests, hence
piecewise linearity of its value. At an interior point
$X$ take the direction of the segment as $\eta$. The
two lexicographic lifts have the signs on the adjacent
sides of $X$ for every finite list of tests. Both
belong to the cone. By Theorem~\ref{th:height} their
values project to the value at $X$, and
Proposition~\ref{prop:slopesequal} says that the two slopes
are equal in the common coordinates. This last assertion
does not depend on the lift $\xi$ in~\eqref{eq:secondary}.
The comparison with the endpoints gives continuity
there as well. Thus the restriction to every segment
is affine. On one relatively open piece the value is
a specific integral linear form. By segments that
form works everywhere. Lemma~\ref{lem:sign} and the
detector give the same conclusion for ordered weights.

Conversely, linearity makes $k_w=l_w$ in every such
comparison. Apply Proposition~\ref{prop:slopeconverse}
to all primary levels. For a fixed triple of indices
the leading coefficient is determined by finitely many
tests. Its value is constant on each open interval of
the subdivision of the segment, and the two lifts at
each cut give equality with the value at the cut.
At either endpoint one may still take both lifts since
the cone is relatively open. Thus all leading coefficients
are constant. The same argument applies to the leading trace
at each fixed index, since the column of $C_w$, its trace and
the value of $w$ are determined by finitely many sign tests.
Both statements extend to ordered weights by those tests.
Under {\rm(H4)} the multiplication tables determine the
partitions. The
implication from {\rm(3)} to {\rm(1)} is immediate.

Finally take a basis of the real span of the cone
consisting of integral points inside it. At each such
point the possible values are nonnegative integers
bounded by Proposition~\ref{prop:top}. The tuple of
values on this finite basis determines a linear form
on the cone. Only finitely many tuples are possible.
For a zero-dimensional cone the only value is zero.
\end{proof}

\begin{example}\label{ex:rigidity}
Take both weights strictly positive.
In $W(A_1)\times W(A_1)$ the values at the two simple
reflections interchange order at equality, but neither
has a change of slope. The fourth value, on the product,
is the sum of the two simple weights. There is no positive
wall for the partitions. In $W(A_1)*W(A_1)$ the product
has value the maximum of the two weights, and equality
is a wall. These are the two extreme cases of comparing
cliques in the right-angled case of \cite{XieComplete}.
\end{example}

\subsection{The smallest arrangement for constancy}\label{sub:bend}

In rank three, Gao and Xie
\cite[Theorem~9.2, \S\S9.3--9.4 and Figure~1]{GaoXie}
distinguish critical equalities of $a$-values from equalities
between indices in distinct two-sided cells.
For the essential arrangement in finite type $B$ see
\cite[Theorem~4.9]{ZS}. In affine type $C$,
\cite[Corollary~5.9]{ZAffine} forces particular hyperplanes
from support ideals, even for one of the three partitions.
Here we detect all necessary hyperplanes for simultaneous
constancy from changes of the individual degree functions.
\begin{corollary}\label{cor:minarr}
Assume P1 and P4 on a dense set of strictly positive
integral directions and {\rm(H4)} at all nonnegative
integral weights. The following assertions are equivalent.
\begin{enumerate}
\item The number of values of $\ba$ has a uniform finite
bound at strictly positive integral weights.
\item Some finite complete rational arrangement has
constant two-sided partitions on its open chambers.
\item Conjecture~A{\rm(a)} holds.
\end{enumerate}
In {\rm(1)} it suffices to have the bound on a dense set
of strictly positive integral directions. Any arrangement
as in {\rm(2)} works in {\rm(3)}.
When these conditions hold, there is a unique smallest
complete arrangement for {\rm(3)}. In addition to the
coordinates its hyperplanes are those across which
some $\ba(w)$ changes linear form between adjacent
chambers. This description is independent of the
initial arrangement. If A holds, the arrangement is
Bonnaf\'e's essential one.
\end{corollary}
\begin{proof}
The first assertion gives the third by Theorem~\ref{th:fan}
and Corollary~\ref{cor:allfaces}. The third implies the
second. On each chamber in the second assertion apply
Theorem~\ref{th:rigidity}. This gives the first assertion
by taking the union of the lists from the finitely many
positive chambers and projecting to their faces. Indeed
for $X$ on a face take any incident chamber and $Y$ in
it. The lift $(X,Y)$ lies in that chamber and specializes
to $X$. Thus each linear form for a specified index
on the chamber works also on its closure. The converse
in Theorem~\ref{th:rigidity} applied to each facet gives
the assertion about the same arrangement.

At a change of linear form the open common face of the
adjacent chambers cannot meet the interior of any chamber
for a second arrangement having {\rm(2)}. Its supporting
hyperplane must therefore occur in the second arrangement,
by finiteness. Retain only the coordinates and these
necessary hyperplanes. Any two original chambers in a
new chamber are connected by successive crossings of
omitted hyperplanes, by taking a segment in general
position. For each index the forms agree across every
such crossing. Their extensions to closures give linearity
throughout each new chamber, hence {\rm(3)}. Finally
coarsening an arrangement that has {\rm(3)} while
retaining {\rm(3)} does not change the incident chamber
relations at any point. Each old incident chamber lies
in a new one, and each new one admits an incident old
chamber by a generic perturbation. Translation uses
only the coordinate signs. Thus if A holds the smallest
arrangement here has both its properties.
\end{proof}

\subsection{A polytope for the ordered levels}\label{sub:normalfan}

There may be many redundant comparisons in a list
of forms supplying the values. We construct an intrinsic
fan for the levels.
Section~\ref{sub:bend} determined the smallest arrangement for
the partitions alone. We now retain the order of the levels as well.

Assume P1 and P4 on a dense set of strictly positive
integral directions and a uniform bound on the number
of distinct values there. On real weight space consider
the functions
\[
                     L\longmapsto \ba_L(w)\qquad(w\in W).
\]
There are only finitely many different functions, by
Theorem~\ref{th:fan}, projection to faces and sign
changes. Each is continuous. Indeed its form on an open
chamber gives its value on the closure by a lexicographic
lift and Theorem~\ref{th:height}. For the analogous limit
of character degrees along integral perturbations in finite
type compare \cite[proof of Proposition~5.1, (5.1)]{ZOrder}.
Choose a finite set
$F\subset W$ representing the distinct functions once
each. At $L$ write the values on $F$ in decreasing order,
\[
                s_1(L)\ge s_2(L)\ge\cdots\ge s_q(L),
                   \qquad q=|F|.
\]
Keep all repetitions in this list.

\begin{theorem}\label{th:polytope}
There is a coarsest complete rational polyhedral fan
on whose relatively open cones the coordinate signs
and ordered level sets are fixed and the values on
the levels are linear. It is the normal fan of a
rational polytope. A support function for such a polytope is
\begin{equation}\label{eq:support}
    K\sum_{\sigma\in\bar S}|L(\sigma)|
                   +\sum_{i=1}^q\epsilon^{i-1}s_i(L)
\end{equation}
for every sufficiently small positive rational $\epsilon$
and then every sufficiently large positive integer $K$.
The leading products and traces are fixed on the relatively
open cones, including for ordered weights with the
corresponding signs of defining forms. If {\rm(H4)} holds throughout the relative interior of a cone,
all three partitions are constant on that relative interior.
\end{theorem}

\begin{proof}
Start with a finite complete arrangement for the ordered
levels by Theorem~\ref{th:fan} and
Corollary~\ref{cor:allfaces}. Consider two adjacent open
chambers in one orthant, reflecting to positive weights.
We show that the first entry of the sorted list to change
linear form, if any, bends strictly convexly across
the common facet. We will also see that if no entry
changes form then the level sets agree in the chambers.

Take the open convex cone obtained by dropping the one
sign at this crossing while retaining the other strict
signs. Starting with the highest level, suppose we have
identified the first $j-1$ levels with common forms and
index sets throughout this cone. Take the quotient of
Lemma~\ref{lem:universal} by these levels. Its standard
products are the same Laurent expressions on the two
sides. If there are remaining indices, the next value
on either chamber is supplied by a largest exponent
of these products, as in the proof of Theorem~\ref{th:fan}.
The exponent at a generic point is the linear form
on that chamber, since evaluation there is injective.
It dominates all other exponents there and hence
throughout that open chamber by density of generic
real points. Dominance over any different exponent is
strict in the chamber by linearity.

If the two forms agree, their common exponent strictly
dominates all others also on the intervening facet,
since a linear inequality strict on both sides is strict
there. Its unchanged table gives the next index set
on the entire cone, by the nonzero outputs. In particular
the number of representatives of this level in $F$ is
the same. This continues the induction. If instead the
forms differ, each strictly dominates the other on its
own side. They agree at the facet by continuity of the
sorted entries. Since the earlier blocks of the list
coincide with their multiplicities, the first different
entry is the maximum of the two forms locally. This
proves both assertions.

Across a common facet, the jump of the directional
derivative in a fixed transverse direction of the second
sum in~\eqref{eq:support} is a polynomial in $\epsilon$.
The first nonzero coefficient is positive at every
crossing where the ordered data change. There are finitely
many crossings. Choose $\epsilon$ small enough to give
strictly positive jumps at all these crossings at once.
Choose $K$ to make the jumps strictly positive at the
coordinate crossings as well. Continuity and the slope
criterion on line segments in general position now give
convexity, by approximation for arbitrary segments.
The function is the maximum of its finitely many chamber
forms. The convex hull of those forms is the desired
rational polytope.

Two original chambers within a maximal linearity domain
can be connected across facets inside that domain.
Their ordered level sets and forms agree by the first
part of the proof. The forms extend to the closure.
On the relative interior of a face any equality between
two of the weakly ordered forms persists throughout that
face. Consequently the level sets there are the same
mergers everywhere. Conversely, on a relatively open
cone with the stated data,~\eqref{eq:support} is linear.
Any one of the maximizing chamber forms at an interior
point agrees with it on that cone, by linearity and
domination. This proves refinement by every fan with
the stated properties.

For ordered weights use the same finite sign tests and
the formulas on the closures. On each relatively open
cone Theorem~\ref{th:rigidity} gives the leading products and
traces by linearity, without using {\rm(H4)} for this step. Apply
Proposition~\ref{prop:multgraph} for the partitions.
\end{proof}

\begin{example}\label{ex:polys}
In rank two take $a,b$ to be the absolute values of the
two simple weights and put $M=\max(a,b)$, $m=\min(a,b)$.
The lists below follow from Section~\ref{sub:markers}.
For $I_2(4)$ the two alternating words of length three
give different functions, but the words of length two
give the same function. This explains the multiplicities.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
System & Sorted values on $F$ & Vertex up to scaling\\
\midrule
$A_1\times A_1$ & $a+b,M,m,0$ & $(6,5)$\\
$I_2(4)$ & $2a+2b,2M-m,M,M,M,m,0$ & $(110,49)$\\
$I_2(\infty)$ & $M,M,m,0$ & $(6,1)$\\
\bottomrule
\end{tabular}
\end{center}
Here $\epsilon=1/2$ and $K=0$ already work, as one
sees by summing the lists. Take all signed permutations
of the given vertex and their convex hull. The three
polytopes below have the same normal fan, with rays
along the axes and diagonals. The diagonal in the
positive quadrant is needed for the order in all three
systems and for the cell partitions only in the last two.
\begin{center}
\begin{tikzpicture}[scale=1.13,every node/.style={font=\small}]
\foreach \offset/\ratio/\name in {0/0.833333/{A_1\times A_1},
             3.55/0.445455/{I_2(4)},7.1/0.166667/{I_2(\infty)}}{
 \begin{scope}[xshift=\offset cm]
 \fill[blue!6] (1,\ratio)--(\ratio,1)--(-\ratio,1)--(-1,\ratio)
    --(-1,-\ratio)--(-\ratio,-1)--(\ratio,-1)--(1,-\ratio)--cycle;
 \draw[gray!75,thin] (-1.2,0)--(1.2,0) (0,-1.2)--(0,1.2);
 \draw[semithick] (1,\ratio)--(\ratio,1)--(-\ratio,1)--(-1,\ratio)
    --(-1,-\ratio)--(-\ratio,-1)--(\ratio,-1)--(1,-\ratio)--cycle;
 \fill[blue!50!black] (1,\ratio) circle(1.65pt);
 \node at (0,-1.55) {$\name$};
 \end{scope}
}
\end{tikzpicture}
\end{center}
\end{example}

\subsection{A rank test for discarding comparisons}\label{sub:sprank}

In~\eqref{eq:sparr} many comparisons can be discarded
without knowing any cells. Use the hypotheses of
Corollary~\ref{cor:sparr} on a dense set of positive
integral directions. Put
\[
   V^0=\operatorname{span}_k\{Q_{J,\chi}\}\subset k[\Lambda].
\]
For a positive real weight $X$ and $f\in V^0$ put
$d_X(f)=\max_{\mu\in\operatorname{supp} f}X(\mu)$,
with $d_X(0)=-\infty$. Keep distinct monomials distinct,
even for equal $X$-values. Write
\begin{equation}\label{eq:sprank}
  r_X(h)=\dim_k
       \frac{\{f\in V^0:d_X(f)\le h\}}
            {\{f\in V^0:d_X(f)<h\}} .
\end{equation}
This is the increase in column rank on adjoining all
columns of weight $h$ to those of strictly greater
weight in the coefficient matrix of the $Q_{J,\chi}$.
Thus every refinement of the decreasing order has
exactly $r_X(h)$ pivots of weight $h$. Multiplication by
a nonzero Laurent polynomial $g$ translates all these
weights by $d_X(g)$, since the two highest homogeneous
parts have nonzero product. In particular
$r_X(m_D(X)-2e)$ is independent of the choice of
common denominator, by passing to a common multiple.

\begin{proposition}\label{prop:sprank}
Fix a positive real weight $X$ and an injective
refinement $Y=(X,\eta)$. The number of distinct
$Y$-values above the $X$-value $e$ is at most
\[
                           r_X(m_D(X)-2e).
\]
In~\eqref{eq:sparr} retain only the supporting
hyperplanes of positive codimension-one facets on
which, at a relative interior point $X$,
\begin{equation}\label{eq:rankcollision}
                  r_X(m_D(X)-2e)\ge2
            \qquad\text{for some }0<e\le M(X).
\end{equation}
Keep also the coordinate hyperplanes. The conclusions
of Corollary~\ref{cor:sparr} about the arrangement
hold for this smaller list, with sign images as before.
In testing a facet it suffices to count those pivots
$\mu$ in each adjacent chamber for which
$\delta-\mu\in2\Lambda$, where $\delta$ is the highest
exponent of $D$ there. At least one of the two counts
over the given value must be at least two for the
facet to be needed.
\end{proposition}

\begin{proof}
At the injective weight $Y$, keep all the comparisons
on $U$ and the finite tests for any given index in
the proof of Corollary~\ref{cor:sparr}. Applying
Theorem~\ref{th:spbound} on the dense set shows that
$\delta-2\ba_Y(w)$ is a pivot of the full matrix
in the $Y$-order. Indeed all its columns are kept
distinct and in that order. Projection to $X$ proves
the bound, with the indicated parity condition.

Consider a common facet between two positive chambers.
Choose $X$ in its relative interior with kernel on
$\Lambda$ of rank one and take opposite injective
refinements $Y,Z$ as in Section~\ref{sub:primaryalgebra}.
For a given primary level $V$, suppose each refinement
gives only one value on $V$. Denote the two secondary
exponents of~\eqref{eq:secondary} by $k,l$, respectively.
In the common basis of Lemma~\ref{lem:orthogonal} the
largest exponent of $\sigma$ is $-k$ and the smallest
is $-l$, by~\eqref{eq:high}, \eqref{eq:low} and the
existence of distinguished elements at either order.
Thus $k\le l$. In the same basis the largest product
exponent is $k$ and the smallest is $l$, by the
nonzero leading products and the strict bounds on
the changes of basis and their inverses. Hence
$l\le k$. This is the argument of
Proposition~\ref{prop:slopesequal} on the entire
level. It requires no hypothesis about the cells.

Consequently, unless some primary level splits on
at least one side, all ordered levels and their forms
agree across this crossing. The value zero cannot
split at a positive weight, since a nonidentity
element has a simple descent and thus strictly
positive value. The first assertion gives the
necessary test~\eqref{eq:rankcollision}. One can use
the same pivots everywhere on each adjacent chamber,
and their ties on the facet are fixed. Connecting
the old chambers inside any new one by successive
crossings, as in Corollary~\ref{cor:minarr}, gives
common ordered levels with common forms. On a face,
specialize the forms from an incident chamber.
Equalities between these weakly ordered forms at
one relative interior point persist on the entire
face. This proves the assertion for the ordered levels
and hence for the leading tables and, under {\rm(H4)},
the partitions by Theorem~\ref{th:fan}.
\end{proof}

\begin{example}\label{ex:sprank}
In $I_2(4)$ use independent variables $A=z_s^2$,
$B=z_t^2$ and put
\[
           D=(1+A)(1+B)(1+AB)(A+B).
\]
As in Example~\ref{ex:spfour} the five numerators are
\[
 A+B,\quad A^2B^2(A+B),\quad A^2(1+AB),\quad
 B^2(1+AB),\quad AB(1+A)(1+B).
\]
For $a=L(s)>b=L(t)>0$ their highest monomials, in
decreasing order, are
\[
            A^3B^2,\quad A^3B,\quad A^2B^2,\quad
            AB^3,\quad A .
\]
They are distinct and thus give all five pivots. For
$b>a$ interchange $A$ and $B$. The support comparisons
give the five positive ratios
$b/a=1/3,1/2,1,2,3$. The rank test keeps just $1$,
the actual positive wall, already known from the dihedral classification
\cite[Proposition~5.1]{BonSemi}. The three middle pivots
coalesce in weight there, even though specialization
gives the smaller space in Example~\ref{ex:spfour}.

\roomfor{17}
The following diagram shows the difference between the candidate comparison rays
(dashed) and the retained positive wall (solid).
\begin{center}
\begin{tikzpicture}[scale=1.12]
 \draw[->] (0,0)--(4.0,0) node[right] {$a$};
 \draw[->] (0,0)--(0,4.0) node[above] {$b$};
 \draw[dashed,gray] (0,0)--(3.6,1.2) node[right,black] {$1/3$};
 \draw[dashed,gray] (0,0)--(3.4,1.7) node[right,black] {$1/2$};
 \draw[thick] (0,0)--(3.2,3.2) node[above right] {$1$};
 \draw[dashed,gray] (0,0)--(1.7,3.4) node[above,black] {$2$};
 \draw[dashed,gray] (0,0)--(1.2,3.6) node[above,black] {$3$};
 \node[align=left] at (3.15,0.45) {\small $b/a$};
\end{tikzpicture}
\end{center}
\end{example}

\section{Tests for constancy and coefficient commutation}\label{sec:tests}

\subsection{One ordered weight on each facet}\label{sub:oneorder}

A finite arrangement for the levels allows a further
reduction in the hypotheses. It concerns the number
of parameter choices. The identities at any one choice
still involve the entire group.

Let $\mathcal C$ be a relatively open rational polyhedral
cone as in Section~\ref{sub:relations}. Suppose the
level sets, in decreasing order, are fixed on
$\mathcal C$, and that each level has a fixed linear
form for its value. We require the hypotheses on all
ordered weights of the cone. Assume {\rm(T)} and the
comparisons of Theorems~\ref{th:relative} and
\ref{th:height}, for example by Theorem~\ref{th:dense}.
For a level with finitely many higher levels the
leading table is constant by the quotient argument
of Theorem~\ref{th:fan}.

\begin{theorem}[One order on a cone]\label{th:oneorder}
Suppose there are finitely many levels. Choose any
real weight $P_0\in\mathcal C$ and any refinement
$P=(P_0,\eta)$ injective on $\Lambda_{\mathcal C}$.
In particular an injective real weight can serve
as $P$ itself. Suppose P15 holds at $P$ and on each
level at $P$ the rational leading ring is spanned
by its products. Then P15 holds at every ordered
weight of $\mathcal C$. If P2 and P15 hold at $P$,
then {\rm(H1)--(H4)} hold throughout $\mathcal C$
without any further assumption on products.
If $W$ is finite, one may use any generic order $P$
in the cone.
\end{theorem}

In particular, assume P1 and P4 on a dense set of
positive integral directions and a uniform bound for the
number of values there. By Theorems~\ref{th:dense}
and~\ref{th:fan} and Corollary~\ref{cor:allfaces}, we can
choose a finite arrangement controlling the ordered levels
on all nonnegative facets. On this arrangement the full
integral hypothesis is equivalent to P2 and P15 at one
order as above on each such facet. Necessity follows
from Theorem~\ref{th:local} and
Corollary~\ref{cor:fourinputs}. It is important to include
proper faces where distinct values coalesce.

We prove the theorem one level at a time. The reduction
of P15 to commutation with leading multiplications has
a finite-type precedent in \cite[Lemma~4.7]{Giso}.
Here we have to change the basis of the whole level
while keeping the two sets of operators separate.

\subsection{Two spaces of multipliers}\label{sub:multipliers}

Let $V$ be an associative algebra over $\Q$ with product
$m(x,y)=xy$, spanned by its products. We will use the
leading algebra on a single level, for which local units
suffice. Use a basis indexed by a subset of $W$. Work
also over a group ring $A=\Q[\Xi]$ for a free lattice
$\Xi$ of finite rank. A matrix of an endomorphism always
has finite columns. Over either coefficient ring put
\begin{align*}
 \mathcal L_m&=\{D:D(xy)=D(x)y\},&
 \mathcal R_m&=\{D:D(xy)=xD(y)\}.
\end{align*}
These spaces centralize each other. For $D\in\mathcal L_m$
and $F\in\mathcal R_m$, both composites send $xy$ to
$D(x)F(y)$, and the products span. They are mutual
centralizers since they contain the left and right
regular actions $L_x,R_y$. The space $\mathcal S_m$
of bilinear maps $p$ such that
\[
       p(x,\,\cdot\,)\in\mathcal L_m,\qquad
       p(\,\cdot\,,y)\in\mathcal R_m
                       \qquad(x,y\in V)
\]
is given by linear equations with rational coefficients.
Membership in each of these spaces over $A$ can be
tested coefficient by coefficient.

For an invertible matrix $N$ put
$p^N(x,y)=N^{-1}p(Nx,Ny)$. Let $G_m$ be the group
of Bruhat unitriangular matrices whose conjugations
preserve both spaces of multipliers in both directions.
Thus $\mathcal S_m$ is stable under $p\mapsto p^N$
for $N\in G_m$.

\begin{lemma}\label{lem:normalizer}
For a Bruhat unitriangular matrix $N$ the following
conditions are equivalent.
\begin{enumerate}
\item $N\in G_m$.
\item $m^N\in\mathcal S_m$.
\item For $D=\log N$ the bilinear map
\begin{equation}\label{eq:infinitesimal}
        (x,y)\longmapsto (Dx)y+x(Dy)-D(xy)
\end{equation}
belongs to $\mathcal S_m$.
\end{enumerate}
They apply also over any commutative $\Q$-algebra
by scalar extension of the product and the same equations.
The logarithm is a finite
calculation on each column.
\end{lemma}
\begin{proof}
The first condition gives the second. Conversely the
second gives
\[
 N^{-1}L_xN\in\mathcal L_m,\qquad
 N^{-1}R_yN\in\mathcal R_m
                 \qquad(x,y\in V).
\]
Thus the conjugates by $N$ of all left multipliers
commute with every $R_y$, so are left multipliers.
The right-hand argument is identical. Using these
inclusions on the regular actions and repeating with
$N^{-1}$ proves equality in both directions.

Suppose $N\in G_m$. For each integer $j$ condition
(2) holds for $N^j=\exp(jD)$. In each defining equation
at fixed inputs the expressions are polynomials in $j$.
Indeed logarithms, exponentials and products of these
matrices are finite on lower Bruhat intervals, and
each algebra product has finite support. Taking the
linear term at zero gives (3), since a polynomial
identity on all integers is an identity over any
$\Q$-algebra by rational interpolation.

Conversely (3) means that $[D,L_x]\in\mathcal L_m$
and $[D,R_y]\in\mathcal R_m$ for all $x,y$.
For $F\in\mathcal L_m$ we have
$[[D,F],R_y]=-[F,[D,R_y]]=0$, hence $[D,F]$ belongs
to $\mathcal L_m$. The same holds on the right.
Exponentiating proves (1). More explicitly, in
$\exp(tD)F\exp(-tD)$ the coefficient of $t^j$ is the
$j$-fold commutator divided by $j!$. On each input only
finitely many of these coefficients can be nonzero,
since $D$ is strictly triangular and $F$ has finite
columns. We can evaluate at both $t=1$ and $t=-1$.
\end{proof}

We use a particular choice of representatives for the
right cosets modulo $G_m$. Order the basis $e_1,e_2,\ldots$
by increasing length, breaking ties arbitrarily. Write
$\mathfrak g$ for the rational space of strictly Bruhat
triangular $D$ satisfying~\eqref{eq:infinitesimal} in
the sense of Lemma~\ref{lem:normalizer}(3). Let
\[
 E_i=\{D e_i:D\in\mathfrak g,\ D e_j=0\text{ for }j<i\}.
\]
This is a finite-dimensional space. Use as pivots the
possible last nonzero positions of vectors of $E_i$.
Call a unitriangular matrix $U$ normalized if all these
pivots of $U e_i-e_i$ vanish for every $i$.

\begin{lemma}\label{lem:elimination}
Let $N$ be Bruhat unitriangular over $A$.
\begin{enumerate}
\item There is a unique normalized $U$ with $N=UH$ for
some $H\in G_m$. For any order on $\Xi$, if the
off-diagonal entries of $N$ have strictly negative
exponents, the same holds for $U$ and $H$.
\item If $F$ is Bruhat unitriangular with strictly negative
exponents off its diagonal and
$F\overline F^{-1}\in G_m$, then $F\in G_m$.
Here bar on a matrix inverts exponents entrywise.
\end{enumerate}
\end{lemma}
\begin{proof}
In (1) proceed by columns. Choose a basis of $E_i$
with distinct last positions and coefficient one
there, and lift each vector to a member of $\mathfrak g$
vanishing on the earlier columns. If $M$ is the current
matrix, right multiplication by $\exp D$ for an
$A$-linear combination of these lifts fixes the earlier
columns and adds $M D e_i$ to column $i$. The images by
$M$ of the chosen basis have the same last positions
and coefficients. Hence a triangular system with
diagonal one clears the pivots. If the original
corrections had strictly negative exponents, the
multipliers used to clear them have only such exponents.
The exponential then has the same property off the
diagonal. Every column stabilizes, and all identities
in Lemma~\ref{lem:normalizer}(2) pass to the limit by
finite supports. If two normalized matrices differed
by right multiplication by $H\in G_m$, at the first
changed column $i$ we would have
$(H-1)e_i=(\log H)e_i\in A E_i$. Its last nonzero
position would remain a pivot after multiplication
by the first matrix. This is impossible. Here and below
$A E_i$ denotes the span over $A$. The membership
follows by taking individual coefficients in the
linear equations for $\mathfrak g$.

For (2), suppose a member of $G_m$ with the same
negativity has been chosen agreeing with $F$ on the
first $i-1$ columns. Multiply $F$ on the left by its
inverse and call the result $F'$. It still satisfies
the premise since $G_m$ is stable under bar. Write
$F'e_i=e_i+u$. The $i$-th column of
$\log(F'\overline{F'}^{-1})$ is $u-\bar u$, the earlier
ones being zero. Thus $u-\bar u\in A E_i$. Taking the
strictly negative part gives $u\in A E_i$. Lift $u$
as above and exponentiate. Multiplying the previously
chosen member on the right by this exponential gives
agreement through column $i$. Start with the identity
and use finite supports once more to conclude.
\end{proof}

\subsection{The product in coordinates common to a cone}\label{sub:coneproduct}

Take $\Xi=\Lambda_{\mathcal C}$ and fix a level of
value $\lambda\in\Xi$. All changes of basis below
can be made over $\Q[\Xi]$, since commutation of
integral operators can be checked over $\Q$.
Call an exponent $\gamma\in\Xi$ strictly negative on
the cone if $L(\gamma)<0$ throughout $\mathcal C$.
Equivalently this holds at all generic real points
of the cone. Indeed nonpositivity extends by continuity,
equality at an interior point implies identically zero
on the span, and finite signs handle ordered weights.

Let $D$ be the index set of the level. Take the universal
weak cut modulo the strict cut using
Lemma~\ref{lem:universal} for both. For $w\in D$ use
as basis vector $a_w$ the image of~\eqref{eq:reducedrel}
for the weak cut. Its expansion in the canonical basis
at any weight $L$ has leading term $C_w^L$ and strictly
negative lower coefficients. Indeed the elimination
giving~\eqref{eq:reducedrel} uses only negative powers
for the corrections. All terms from the strict cut
are then discarded. Write $N_L$ for the matrix whose
columns are the canonical basis in the $a$-coordinates,
after evaluation at $L$. In particular $N_L$ is
unitriangular with strictly negative lower coefficients.
Let $\beta$ be the matrix of the bar involution before
evaluation, so bar acts on coefficient vectors by
$u\mapsto\beta\bar u$. Then
\begin{equation}\label{eq:barlevel}
          N_L\overline{N_L}^{-1}=\operatorname{ev}_L\beta ,
\end{equation}
where $\operatorname{ev}_L$ evaluates the group ring
on the weight $L$.

Denote the product in the $a$-basis, multiplied by
$v^{-\lambda}$, by $p$. Every exponent in $p$ other
than zero is strictly negative on the cone. The constant
table is the common leading multiplication $m$.
Indeed in any generic real order the bound and top
table hold in the canonical basis and thus in the
$a$-basis by the two strictly negative changes.
Also
\begin{equation}\label{eq:tracetable}
   [v^{-L(\lambda)}]\tau(C_w^L)
    =[v^{-\lambda}]\tau(r_w)\qquad(w\in D).
\end{equation}
Use the trace of the representative for the weak cut
before quotienting. Each correction has trace degree
strictly below $-L(\lambda)$ by P1. On the right the
bound holds in all generic real orders, so no other
exponent can specialize to equality on $\mathcal C$.
Consequently the leading trace, and hence P2, is
constant on the cone.

\begin{proof}[Proof of Theorem~\ref{th:oneorder}]
Use $P$ to identify the parameter ring over $\Q$ with
$A=\Q[\Xi]$. The product $m$ spans its space by
hypothesis. In the version with P2 this follows
from the local units of Corollary~\ref{cor:fourinputs}.
P15 at $P$ implies that each coefficient
of every ordinary left action on the level in its
canonical basis is in $\mathcal L_m$. Indeed it commutes
with every right multiplication in $m$, by taking leading
right coefficients in P15. The analogous statement holds
on the right. In particular
\[
                       p^{N_P}\in\mathcal S_m .
\]
Use Lemma~\ref{lem:elimination}(1) to write $N_P=UH$.
Then $p^U\in\mathcal S_m$.

\smallskip
\noindent\emph{All corrections of $U$ are strictly negative
on the cone.}
The case $\Xi=0$ is immediate. There is a number
$\delta>0$ such that every exponent strictly negative
on the cone has $P_0$-degree at most $-\delta$.
Indeed a small ball about $P_0$ in the relative span
lies in the cone. Its radius times the norm of a
nonzero lattice form bounds the absolute value at
$P_0$ from below for a form of constant strict sign.
The lattice is discrete.

The corrections of $U$ are negative in the order
$P$, hence have $P_0$-degree at most zero. In the
rational algebra of monomials of nonpositive $P_0$-degree
reduce modulo the ideal spanned by those of degree
at most $-\delta$. In this quotient $p$ becomes $m$.
Since $p^U\in\mathcal S_m$, Lemma~\ref{lem:normalizer}
shows that the reduced $\log U$ satisfies the linear
equations of $\mathfrak g$. In the first column where
the reduced $U$ differs from the identity its correction
is exactly the corresponding column of the reduced
logarithm. At any nonzero monomial coefficient this
would give a nonzero vector of $E_i$ with all its
pivots zero. This is impossible. Thus all corrections
already have $P_0$-degree at most $-\delta$.

Induct on $n\ge1$ in bands of $P_0$-degrees
$(-(n+1)\delta,-n\delta]$. Take a $\gamma$ in this band
which is not strictly negative on the cone. In the
coefficient at $\gamma$ of $p^U$ the only possible
contribution is
\[
       m(Dx,y)+m(x,Dy)-D m(x,y),\qquad D=[v^\gamma]U .
\]
In fact each term using two or more negative primary
degrees uses only degrees already treated. The sum of
their exponents is strictly negative on the cone.
The same exclusion applies to any nonconstant term
of $p$ alone. This argument applies also to $U^{-1}$
by its finite expansion on each column. Thus
$D\in\mathfrak g$. Its pivot entries vanish by normalization.
Its first nonzero column, if any, would belong to $E_i$
at that column $i$ and have a pivot. Therefore $D=0$,
completing the induction.

For a finite level one can instead take a largest
offending exponent of $U$ in the order $P$, if there is
one. There are only finitely many exponents. Any contribution
using two or more strictly negative exponents must then
use strictly larger exponents, so the same argument
excludes this one. This proves the variant for finite $W$.

\smallskip
\noindent\emph{Changing the weight.}
For any $L\in\mathcal C$ set
$H_L=(\operatorname{ev}_L U)^{-1}N_L$. Its off-diagonal
entries have strictly negative exponents by the first step.
By~\eqref{eq:barlevel},
\[
 H_L\overline{H_L}^{-1}
   =\operatorname{ev}_L(U^{-1}\beta\bar U)
   =\operatorname{ev}_L(H\bar H^{-1})\in G_m .
\]
Here the equations of Lemma~\ref{lem:normalizer}(2)
commute with evaluation. Lemma~\ref{lem:elimination}(2)
gives $H_L\in G_m$.

In the coordinates obtained from the $a$-basis by $U$,
every left action by a standard generator belongs to
$\mathcal L_m$ over $A$, since this holds in the
$P$-canonical basis and $H$ normalizes that space.
Similarly the right actions belong to $\mathcal R_m$.
Evaluate at $L$ and change coordinates by $H_L$.
The two assertions persist, so all left and right
coefficients commute independently at $L$. This is P15.
If P2 is assumed, it persists by~\eqref{eq:tracetable}.
In that case apply Corollary~\ref{cor:fourinputs}
on all levels.
\end{proof}

\begin{example}\label{ex:oneorder}
In the infinite dihedral group take $0<a=L(s)<L(t)=b$.
The levels are $b,a,0$. On the first, $D$ consists of
the words containing $t$. For $A_1=v^a,B_1=v^b$ the
column for $tst$ in the $a_w$ coordinates is
\[
 a_{tst}+B_1^{-1}(a_{ts}+a_{st})
               +B_1^{-1}(A_1^{-1}-A_1)a_t .
\]
Indeed the standard coordinates on $D$ are unchanged
in the representatives $a_w$, and the positive-weight dihedral product
in \cite[Example~3.3]{ZDegree} gives the column. The term
$-v^{a-b}$ illustrates the role of strict inequalities
on the whole cone. One can take $(1,2)$ as first
coordinate and $(1,0)$ as second. The equal-parameter
ray has a different first level.
\end{example}

\subsection{Testing the cone from one set of quotient products}\label{sub:quotienttest}

There is a version of Theorem~\ref{th:oneorder} which
requires no prior cell or degree hypotheses away from
the chosen order. It also gives a way to verify that
a proposed cone has the stated levels. The products
in the test are ordinary standard products, including
inputs which are removed by the quotient.

Let $\mathcal C$ be a relatively open rational polyhedral
cone with fixed nonnegative coordinate signs. Put
$\Xi=\Lambda_{\mathcal C}$. Take $P=(P_0,\eta)$ as in
Theorem~\ref{th:oneorder}, with no assumptions yet on
the other weights. Suppose {\rm(H1)--(H4)} hold at $P$,
with finitely many levels $D_1,\ldots,D_r$ of respective
values $\lambda_1,\ldots,\lambda_r\in\Xi$, in decreasing
order. Require the strict order of these forms to persist
throughout $\mathcal C$. For $1\le j\le r$ take
\[
 Q_j=\HH_P\Big/\bigoplus_{w\in D_1\cup\cdots\cup D_{j-1}}
                           \Z[\Xi] C_w^P .
\]
For $x,y\in W$ write the image of $T_x T_y$ in the
basis of surviving standard images, indexed by
$D_j\cup\cdots\cup D_r$. Denote the union of the supports
of all these coefficients in $\Xi$ by $\mathcal B_j$.

\begin{theorem}[A test on the extreme rays]\label{th:raytest}
The following are equivalent.
\begin{enumerate}
\item For each integral generator $\rho$ of an extreme
ray of $\overline{\mathcal C}$,
\begin{equation}\label{eq:raybound}
                 \rho(\gamma)\le\rho(\lambda_j)
       \qquad(1\le j\le r,\ \gamma\in\mathcal B_j).
\end{equation}
\item At every ordered $L$ in $\mathcal C$, properties
{\rm(H1)--(H4)} hold and the ordered levels are $D_j$
with values $L(\lambda_j)$.
\end{enumerate}
The same quotients work by evaluation everywhere in the
cone. The leading products, leading traces and three
partitions are constant there.
\end{theorem}

\begin{proof}
Under (2) use the argument of Lemma~\ref{lem:universal}
inside the cone. All orders and their reversals refining
an interior point and used there lie in the same cone.
Thus the cut relations are common. At every generic real
weight the projected products have degree bounded by the
current value, by changing to the canonical basis before
projection and back to the surviving standard basis
afterwards. This works for arbitrary inputs. The bounds
extend to the rays, proving (1).

Conversely, assume (1). Put $e_j=L(\lambda_j)$.
At each $L\in\mathcal C$ the products in the evaluated
$Q_j$ have degree at most $e_j$. The only exponent
able to attain this degree is $\lambda_j$ itself. Indeed
a difference nonnegative on the rays and zero in the
relative interior vanishes in $\Xi$, and finite signs
give the ordered statement. Thus the table at degree
$e_j$ is the table at $\lambda_j$ for $P$. At $P$ the
latter is the leading table $m_j$ on $D_j$, extended
by zero for any other input. To see this, change both
inputs to the canonical basis, discard the higher levels
and change back in the quotient. The changes are strictly
negative away from the diagonal. At $L$ we may therefore
also replace the two inputs by $C_x^L,C_y^L$ without
changing this table in standard output coordinates.

\smallskip
\noindent\emph{Identifying the kernels.}
Write $\pi_j$ for projection at $L$ into the evaluated
$Q_j$. The vectors $\pi_j C_z^L$ at the surviving
indices form a basis by Bruhat triangularity. Indeed
every removed standard image reduces to strictly
smaller indices. At this point we make no assumption
on the degrees in that reduction. The quotient is bar
stable, so all coordinates of each $\pi_j C_z^L$ in
this basis are bar invariant.

Starting at $j=r$ and decreasing $j$, we prove that
$\pi_j C_z^L=0$ whenever $z$ was removed. Its expansion
can use only indices in $D_j$, by projection to $Q_{j+1}$
and the assertion already proved there. At $j=r$
this is automatic. If the vector were nonzero, let
$M\ge0$ be the largest exponent in its bar-fixed
coordinates. Let $u\ne0$ be its coefficient vector at
$M$ on $D_j$. Choose a signed right selector for a
nonzero component of $u$ in the table $m_j$ at $P$,
with distinguished index $d$. Then in the standard
output coordinates of
\[
                     \pi_j(C_z^L n_d C_d^L)
\]
the coefficient at $M+e_j$ is $m_j(u,n_d t_d)\ne0$,
using the expansion just obtained. This contradicts
the bound for $M>0$ and the vanishing table at a
removed input for $M=0$. Thus all removed canonical
vectors vanish. The surviving ones are a basis, so
this identifies the kernel exactly.

\smallskip
\noindent\emph{Recovering degrees and traces.}
The canonical-to-standard matrix in each quotient now
has strictly negative corrections, because its inverse
is obtained by first expanding each surviving $T_w$
in the full canonical basis and then dropping the
removed indices. The degree bound and table at $e_j$
therefore hold in canonical output coordinates as well.
For outputs in $D_j$ these are exactly the original
coefficients. Every such index occurs by the leading
selectors at $P$. This proves the value formula, P4 by
the kernels, and P7 by the common tables.

For integral $L$ prove P1 by increasing $j$.
Suppose the maximum trace degree $M$ on $D_j$ exceeds
$-e_j$. It exists in this case by integrality and the
upper bound zero. Choose $z$ attaining it and a signed
right selector $n_d t_d$ for $z$ at $P$. Then
$\tau(C_z^L n_d C_d^L)$ has a nonzero coefficient at
$e_j+M>0$. Indeed higher levels contribute only degrees
at most zero by induction, lower levels do not occur,
and at $e_j$ the product on this level has sole term
$t_z$. This contradicts the standard trace pairing.
The result passes to ordered $L$ by finite signs for
the trace at each $z$ and the prescribed linear value.
We have proved (T) throughout the cone. Since the
kernels are known,~\eqref{eq:tracetable} now identifies
the leading trace at every index.

Theorem~\ref{th:oneorder} now applies. Its universal
cut bases are provided directly by the kernels, or
by the same comparison theorems inside $\mathcal C$.
This proves (2), and Proposition~\ref{prop:multgraph}
gives the partitions.
\end{proof}

\begin{example}\label{ex:raytest}
Keep the dihedral cone of Example~\ref{ex:oneorder}.
The rays in the $(a,b)$ coordinates are $(0,1)$ and
$(1,1)$. In $Q_1$ at most one fold occurs. In $Q_2$
one has $T_t=-v^{-b}$, and the quotient is the rank-one
algebra on $s$ with basis $1,T_s$. Indeed $C_t$ is
removed and these two images are the surviving standard
basis. For a product $T_xT_y$ with a total of $k$
letters $s$ and $l$ letters $t$, its image is
$(-v^{-b})^l T_s^k$. For $k\ge1$ its degree is at most
$(k-1)a-lb$ by the quadratic relation. Since the two
words alternate, $k\le l+2$, giving the bound $a$
even on the rays. For $k=0$ the bound is immediate.
In $Q_3$ both letters act by negative monomials
$-v^{-a},-v^{-b}$ and the bound is zero. These are
inequalities on the original exponents, before combining
terms on the boundary.
\end{example}

\subsection{An open cone from a single real weight}\label{sub:single}

The preceding test involves inequalities for infinitely
many products when $W$ is infinite. At an injective real
weight they admit a finite set of defining inequalities.
In fact one can give a smaller neighbourhood using only
a fold bound and the number of values, without knowing
any of the quotient tables.

Fix a rational subspace of real weight space and a
nonempty region in it given by the coordinate signs,
all nonnegative. Take the span of the region as ambient
space, and use its dual lattice $\Xi$ as in
Section~\ref{sub:relations}. Let $P$ be a real weight
in this region which is injective on $\Xi$. We identify
the exponents for $P$ with $\Xi$. Assume {\rm(H1)--(H4)}
at $P$ and a finite list of levels there. Use
$D_j,\lambda_j,Q_j,\mathcal B_j$ as in
Section~\ref{sub:quotienttest}. Put
\[
    \mathcal D_j=\{\lambda_j-\gamma:
                      \gamma\in\mathcal B_j,\
                      \gamma\ne\lambda_j\}.
\]
For a subset $A\subset\Xi$ let $\langle A\rangle_+$
be the additive monoid of finite sums of members
of $A$, including zero.

\begin{theorem}\label{th:onepoint}
The monoid generated by $\mathcal D_1,\ldots,\mathcal D_r$
together is finitely generated. Within the given region,
the strict tests
\begin{equation}\label{eq:exactcone}
    L(\lambda_1)>\cdots>L(\lambda_r),\qquad
    L(\delta)>0\quad
       (\delta\in\mathcal D_j,\ 1\le j\le r)
\end{equation}
give the largest relatively open rational polyhedral
cone containing $P$ on which {\rm(H1)--(H4)} hold and
the ordered levels have these index sets and forms.
The same tests work for ordered weights. In particular
one can pass from $P$ to integral weights while
preserving all the levels, leading tables and cells at
once. No hypothesis on the original system at integral
weights is required.
\end{theorem}

The step that allows one to pass from one quotient
to the next uses the leading right selectors. It also
explains the use of an injective \emph{real} weight.
A lower bound on the cost of each substitution has to
control the number of substitutions at a given exponent.

\begin{lemma}\label{lem:loss}
Suppose $j<r$ and all the elements of $\mathcal D_j$
have $P$-value at least $\epsilon>0$. In the projection
$\pi:Q_j\to Q_{j+1}$, every exponent in the image
of a standard vector indexed by $D_j$ belongs to
$-\langle\mathcal D_j\rangle_+\setminus\{0\}$ in
surviving standard coordinates. In particular
\begin{equation}\label{eq:decrease}
 \mathcal B_{j+1}\ \subseteq\
             \lambda_j-\langle\mathcal D_j\rangle_+ .
\end{equation}
\end{lemma}
\begin{proof}
Write $b_w$ for the standard images in $Q_j$,
for $w$ in the basis of that quotient, and set
$r_w=\pi b_w$. At the indices of $D_j$ all exponents
of $r_w$ are strictly negative for $P$ by elimination
in the canonical basis. At every other basis index
$r_w$ is a standard basis vector in $Q_{j+1}$.

For $z\in D_j$ choose $d$ such that $n_dt_d$ selects
its left cell. In $Q_j$ the product has the form
\[
 v^{-\lambda_j} b_z n_d b_d
     =b_z+\sum_w\sum_{\delta\in\mathcal D_j}
                              a^z_{w,\delta}v^{-\delta}b_w ,
\]
where the sum runs over the basis indices $w$ and
the stated losses $\delta$, and only finitely many
integers $a^z_{w,\delta}$ are nonzero. Indeed the
leading table is unchanged in the standard basis.
Consequently
\begin{equation}\label{eq:substitution}
 r_z=v^{-\lambda_j}r_z n_d r_d
        -\sum_w\sum_{\delta\in\mathcal D_j}
                         a^z_{w,\delta}v^{-\delta}r_w .
\end{equation}
In the product on the right write both factors in
surviving standard coordinates, multiply the corresponding
$b_x,b_y$ in $Q_j$, and project every output $b_w$ to
$r_w$. Here $x,y$ are both outside $D_j$. Hence the
coefficient at $\lambda_j$ is zero. Every term after
normalization again costs some $\delta\in\mathcal D_j$,
in addition to the exponents of the $r$-vectors used.

For any exponent $\gamma$ occurring in a projected
vector, a contributing summand of~\eqref{eq:substitution}
therefore writes it as $-\delta$ plus a sum of exponents
of projected vectors, each of nonpositive $P$-value.
Each of the latter has $P$-value at least
$P(\gamma)+\epsilon$. Induction on
$\lfloor -P(\gamma)/\epsilon\rfloor$ proves the
claim, with the surviving vectors supplying zero.
Projecting any standard product now gives
\eqref{eq:decrease}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:onepoint}]
The first support $\mathcal B_1$ is finite by the
fold bound, including the choices of signs in a fold.
Suppose the monoid through $\mathcal D_j$ has finite
nonzero generators $f_1,\ldots,f_h$ of positive
$P$-value. This gives the gap in Lemma~\ref{lem:loss}.
For an empty generating set the gap condition is
vacuous. By~\eqref{eq:decrease} every new loss is
of the form
\[
      \sum_i n_i f_i-(\lambda_j-\lambda_{j+1}),
                          \qquad n_i\in\Z_{\ge0}.
\]
Among the vectors $(n_i)$ giving actual new losses
there are finitely many componentwise minimal ones
by Dickson's lemma \cite{Dickson}. Append their losses
to the generating set. Every other new loss is one
of these plus a sum of the earlier generators.
This proves finite generation.

The strict tests thus give a relatively open rational
cone containing $P$. On its closure the weak inequalities
of Theorem~\ref{th:raytest} hold. That theorem applies
with $P_0=P$, so gives the stated conclusions. Conversely,
on any cone in the assertion, the necessary ray bounds
of that theorem are strict in the interior for every
nonzero loss, since the cone contains the injective
point $P$. This gives maximality.
\end{proof}

\begin{corollary}\label{cor:uniformcone}
A finite list of sign tests giving a neighbourhood in
Theorem~\ref{th:onepoint} can be formed from the simple
classes in $\Xi$, the weight $P$, an upper bound $r$
for the number of levels at $P$ and an upper bound $N$
for the number of folds. The list works simultaneously
for systems with these data.
\end{corollary}
\begin{proof}
Let $E$ consist of all sums of at most $N$ signed
simple classes, including zero. Set $M=\max P(E)$.
Start with $A_1$ consisting of the differences of
members of $E$ which are positive for $P$. If it
is empty the assertion is immediate. From $A_j$ form
$A_{j+1}$ by adjoining
\[
 \left\{u-v:\ u,v\in\langle A_j\rangle_+,\quad
       P(v)\le M,\quad 0<P(u-v)\le\max P(A_j)\right\}.
\]
These sets are finite, since each summand costs at
least $\min P(A_j)>0$.

By induction $\mathcal D_j\subseteq\langle A_j\rangle_+$.
In fact the first inclusion is clear. For an actual
next level put $v=\lambda_j-\lambda_{j+1}$. This is
in the current monoid by~\eqref{eq:decrease}, since
$\lambda_{j+1}\in\mathcal B_{j+1}$, and $0<P(v)\le M$.
Write a new loss as $u-v$ in that formula. Stop a
sum representing $u$ as soon as its partial sum $u'$
has $P(u')>P(v)$. Then $u'-v$ is one of the adjoined
elements and the remaining terms already belong to
$A_j$. Thus positivity on $A_r$ implies all the tests
of~\eqref{eq:exactcone}, including the strict order.
\end{proof}

\begin{example}\label{ex:onepoint}
For the infinite dihedral example take $P(s)=1$,
$P(t)=\sqrt2$. In the first quotient the support
is $0,\pm a,\pm b$, identifying the classes with
their evaluation forms. At the second step the
description in Example~\ref{ex:raytest} shows that
only positivity of $a$ and $b-a$ is needed. The third
step gives no further inequality. Hence the entire
open cone $0<a<b$ follows from this one real order.
The finite list in Corollary~\ref{cor:uniformcone}
may be larger because it allows sums of losses which
never occur in a quotient product.
\end{example}

\subsection{Testing P15 on a wall}\label{sub:mixedideal}

For the use of opposite refinements in type $B$ see
\cite[round~8, \texttt{INTEGER\_\allowbreak WALL\_\allowbreak SOURCE\_\allowbreak
P15\_\allowbreak BY\_\allowbreak TWO\_\allowbreak SIDED\_\allowbreak APPROACH.md},
\S\S1--2, 8]{TangNotes}. Compare also
\cite[round~14, \texttt{OPPOSITE\_\allowbreak FLAGS\_\allowbreak TO\_\allowbreak
WALL\_\allowbreak P15.md},
\S\S1--4]{TangNotes} for a comparison on rational blocks of finite
rank. The argument here is on the coefficient operators of the given
level and permits an infinite set of indices.
Here is a way to restrict the possible failures of
independent-parameter commutation to \emph{pairs}
of indices. It also gives a criterion using the
algebra of the coefficient operators at a single
weight. We continue to use {\rm(T)}. We do not
assume any units in the leading rings for the
first assertion.

Fix $X$ and a value $e$, and use the rational
coordinate space $\Q\otimes Q_e$ in the $X$-basis.
Write $\mathcal A(X,e)$ for the rational algebra
of endomorphisms generated by all the left and
right coefficient operators on this level. It
contains the identity. Let $\mathfrak n(X,e)$ be
its two-sided ideal generated by the commutators
$LR-RL$, with $L$ a left coefficient operator
and $R$ a right one. Thus {\rm(H4)} on this
level means $\mathfrak n(X,e)=0$. An algebra is
\emph{semiprime} if it has no nonzero two-sided
ideal of square zero, equivalently none with
some power zero.

For semiprimeness of an adjoint-closed image on a single left
cell, compare \cite[round~4, object \texttt{af511e4e7a42},
\S3]{TangNotes}. Here adjoint closure is needed only for the
subalgebra of two-sided regular multiplications.

Consider a nonempty family of refinements $Y\to X$
with {\rm(T)} at $Y$ and its kernel reversal $Y'$
and with {\rm(H4)} at $Y$. We count the length
of a strict chain by the number of strict steps.

\begin{theorem}[A common pair for all refinements]\label{th:commpair}
Let $j\ge1$.
\begin{enumerate}
\item If $\mathfrak n(X,e)^j\ne0$, there are two
fixed indices $x,z$ of value $e$ at $X$ such that
for every refinement in the family there is a chain
\begin{equation}\label{eq:commchain}
 x=x_0>_{LR}^Y x_1>_{LR}^Y\cdots>_{LR}^Y x_j=z .
\end{equation}
All intermediate indices have value $e$ at $X$.
They may depend on the refinement. In particular
if for each ordered pair one can choose a
refinement with $\ba_Y(z)\le\ba_Y(x)$, then
{\rm(H4)} holds on this level.
\item If at one such refinement chains in this
level have bounded length, semiprimeness of
$\mathcal A(X,e)$ implies {\rm(H4)} there.
Conversely, if $J_e^\Q=\Q\otimes J_X[e]$ satisfies
$(J_e^\Q)^2=J_e^\Q$, then {\rm(H4)} on the level
implies semiprimeness, with no chain hypothesis.
\end{enumerate}
\end{theorem}
\begin{proof}
By Theorem~\ref{th:height} the space has the
unitriangular basis $\bar b_w$ for each $Y$.
Every generator of $\mathcal A(X,e)$ in that basis
is weakly decreasing in the two-sided $Y$-preorder,
by specialization of lower sets. On the section
of a single two-sided $Y$-cell the mixed commutators
vanish. Indeed the induced operators are sums of
specialized coefficients on that cell and we have
{\rm(H4)} at $Y$. By Proposition~\ref{prop:multgraph}
the cell is a summand of its $Y$-level for both
actions. As in Theorem~\ref{th:weaktransfer}
the sums need only be evaluated on finite lists
of vectors. Consequently each element of
$\mathfrak n(X,e)$ strictly decreases that preorder.
A nonzero coordinate in a product of $j$ such
operators requires a chain of length at least $j$,
and we may omit intermediate terms to obtain
exactly $j$ steps.

Take $0\ne F\in\mathfrak n(X,e)^j$. In the
$X$-basis take a Bruhat minimal index $x$ whose
column is nonzero and then a Bruhat maximal $z$
in that column's support. For \emph{every} one
of the finer bases, $F(\bar b_x)=F(c_x)$ in
$Q_e$, and its coordinate at $z$ in that basis
is the same nonzero number. The first equality
uses minimality, and the second assertion follows
by unitriangular elimination. This proves (1),
including the final test by strict increase of
the finer values. A chain bound $h$ at one
refinement gives $\mathfrak n(X,e)^{h+1}=0$,
proving the forward implication of (2).

For the converse put $J=J_e^\Q$ and let
$\mathcal B$ be the span of $L_uR_v$ for $u,v\in J$,
where these are regular multiplications in $J$.
They belong to $\mathcal A(X,e)$ by extraction
of the leading degree. The algebra $\mathcal B$
is closed under the adjoint for~\eqref{eq:weakorth}
by cyclic symmetry. Under {\rm(H4)} every left
coefficient operator $P$ commutes with all $R_v$,
so $P L_u=L_{P(u)}$. Similarly a right coefficient
operator $Q$ satisfies $Q R_v=R_{Q(v)}$. In
particular
$\mathcal A(X,e)\mathcal B\subseteq\mathcal B$.

Let $\mathcal I$ be any nonzero two-sided ideal of
$\mathcal A(X,e)$. Since $J=J^3$, the images of
the members of $\mathcal B$ span $J$. Thus for
some $F\in\mathcal I$ and $u,v\in J$ we have
$0\ne D=F L_u R_v\in\mathcal I\cap\mathcal B$.
Its adjoint $D^\dagger$ belongs to $\mathcal B$,
and $D D^\dagger D\in\mathcal I^2$ is nonzero.
Indeed if this operator vanished, taking its
inner product on an input $x$ with $Dx$ would give
$\|D^\dagger Dx\|^2=0$ for all $x$, whence $D=0$.
This proves semiprimeness.
\end{proof}

Two consequences are useful for applying the test.
On a level of finite cardinality, $J_e^\Q$ has a
unit under {\rm(T)}. In fact for the finite basis
$t_i$ the regular left action of $\sum_i t_i^*t_i$
is positive definite by~\eqref{eq:weakorth}. If
all $t_i x=0$ then $x^*x=0$, which forces $x=0$.
By the characteristic polynomial, the identity
is a rational linear combination of positive
powers of this operator. This gives a left identity,
and inversion gives a right identity, necessarily
the same one.

Also, if $J_e^\Q$ is generated as a two-sided ideal
of itself by a finite list, the test for
$\mathfrak n(X,e)^j=0$ can restrict $x$ in
\eqref{eq:commchain} to a finite set. Use the
lower Bruhat intervals of the supports of the
generators on the level. Indeed a nonzero operator
in the ideal must be nonzero on some product of a
generator by regular multiplications, allowing either
side to be empty. Compose on the right with these
operators, still in $\mathfrak n(X,e)^j$. Then a
nonzero column occurs on the support of a generator.
Choose a minimal one below that index as in the
proof.

\begin{example}\label{ex:commpair}
In $I_2(4)$ take $X(s)=X(t)=1$ and the two
opposite refinements at equality. Consider the
level of value one. When $s$ is lighter the
three refined values, in increasing order, occur
on
\[
   \{s\},\qquad\{t,st,ts,sts\},\qquad\{tst\}.
\]
Interchange $s,t$ for the other side, using
Section~\ref{sub:markers}. Each list permits two
strict steps, but there is no common initial
index for two steps. Thus the joint test gives
$\mathfrak n(X,1)^2=0$. A single strict step
does have common endpoints $s,sts$, by the
reduced factor comparison and their values.
So the pair test alone need not give vanishing
in the first power. Here {\rm(H4)} also follows
from the equal-parameter theorem.
\end{example}

\subsection{Open chambers and tests on proper faces}\label{sub:open}

We now drop the standing hypothesis on integral
weights of the walls. Throughout this subsection
suppose P1 and P4 hold on a dense set of strictly
positive integral directions, and P15 holds on
a dense set of strictly positive integral directions.
The sets can be different. We use
Theorem~\ref{th:dense} on all faces. For brevity
an injective weight in the full space means one
with zero kernel on $\Lambda$.

\begin{theorem}[Constancy on open chambers]\label{th:open}
The following conditions are equivalent.
\begin{enumerate}
\item On a dense set of positive integral directions
the number of distinct values of $\ba$ is uniformly
bounded.
\item A finite complete rational arrangement has
constant two-sided partitions on its chambers.
\item A finite complete rational arrangement has
constant left, right and two-sided partitions on
its chambers, and P15 holds at every weight in
these chambers.
\end{enumerate}
The chambers in these assertions include all
ordered weights with their specified signs. Every
arrangement in {\rm(2)} works in {\rm(3)}. The
smallest one consists of the coordinates and
the changes of linear form of individual values
as in Corollary~\ref{cor:minarr}.
\end{theorem}
\begin{proof}
First P15 holds at each injective weight $P$.
Change signs to make $P$ positive. A nonzero
mixed commutator on a given input is witnessed
by finitely many sign tests, as in
Theorem~\ref{th:fan}. Indeed, on the finite
supports for the two compositions the levels
and their equalities are detected by
Lemma~\ref{lem:weaksigns}. At an injective
weight every equality of tested forms is an
identity in the lattice. All remaining tests
are strict. By Lemma~\ref{lem:sign} they hold
on a nonempty open set of real directions, which
meets the set on which P15 is assumed.

Consider any full-dimensional open rational cone
of fixed coordinate signs on which $\ba(w)$ is
linear for every $w$. Let $X$ be an arbitrary
weight in it and $\eta$ any injective real weight.
Both
\[
                    (X,\eta),\qquad (X,-\eta)
\]
are injective weights in the cone. If
$\ba_X(z)=\ba_X(x)$, the differences of the two
finer values at $z$ and $x$ have opposite secondary
coordinates, since we evaluate the same two linear
forms. Theorem~\ref{th:commpair}(1) with $j=1$
gives P15 at $X$. Theorem~\ref{th:rigidity} now
gives all three partitions constant on this cone.

Under (1), Theorem~\ref{th:fan} and
Corollary~\ref{cor:allfaces} give a finite arrangement
with the required linearity, proving (3). Clearly
(3) implies (2). Under (2) the part of
Theorem~\ref{th:rigidity} independent of {\rm(H4)}
gives linearity and a finite list on each chamber.
This proves (3) for the same arrangement. The
positive chambers already give (1), even by
restriction to their union. For the minimality
statement apply the hyperplane deletion argument
of Corollary~\ref{cor:minarr}. In an enlarged chamber
the old forms agree across each deleted hyperplane
and also on it by projection from $(X,\eta)$ with
$\eta$ in an incident old chamber. The argument
above then proves (3) throughout the enlarged chamber.
\end{proof}

Suppose now that the equivalent conditions hold.
Choose a finite arrangement, invariant under sign
changes, fixing the ordered levels, their forms and
their leading tables on every facet. We can take
the comparisons of Theorem~\ref{th:fan}, completed
by coordinates and sign changes. In what follows
we need only facets with nonnegative coordinates
and the incident positive chambers. Mark a level
on such a facet $F$ if there are indices $x,z$ on
it for which
\begin{equation}\label{eq:mark}
       \ba_C(z)>\ba_C(x)
       \quad\text{in every incident positive chamber }C .
\end{equation}
This notation means a strict comparison of the
values throughout $C$. It is well defined by the
choice of arrangement. No chamber level is marked.

\begin{theorem}[A test restricted to the marked levels]\label{th:marked}
P15 holds on every unmarked level and on the level of value
zero at every weight of its facet. For each proper nonnegative
facet $F$ with a marked level of positive value, choose a real
point $P_F$ injective on $\Lambda_F$. Suppose that at $P_F$ the
rational leading ring of each such level is spanned by products.
Then the following are equivalent.
\begin{enumerate}
\item P15 holds for all ordered weights.
\item At each chosen $P_F$ the algebra
$\mathcal A(P_F,e)$ is semiprime for each marked level $e>0$.
\end{enumerate}
When they hold the arrangement satisfies A{\rm(a)}.
There are finitely many choices of weights and
levels in the test. Their algebras need not be
finite dimensional.
\end{theorem}
\begin{proof}
At any $X\in F$ choose for each incident positive
chamber $C$ an injective weight $\eta_C$ in it.
Use the family $Y_C=(X,\eta_C)$ in
Theorem~\ref{th:commpair}. Each $Y_C$ belongs to
$C$, with P15 by Theorem~\ref{th:open}, and the
reversed refinements satisfy {\rm(T)} even at a
coordinate face. Part (1) of the common pair
theorem gives P15 on every unmarked level.
For the zero level let $I$ be the set of zero generators at $X$.
Theorem~\ref{th:dense} gives $\ba_X=0$ on $W_I$ by parabolic
restriction. If $w\notin W_I$, a reduced word for $w$ contains
a positive letter $s$. Its canonical product has $C_w$ as
leading Bruhat term, so $w\le_{LR}s$ and
$\ba_X(w)\ge\ba_X(s)=X(s)>0$ by P4. Thus the zero section has
basis $C_u=T_u$ for $u\in W_I$. Each positive $C_s$ belongs
to the strictly higher ideal, so $T_s$ acts there on the zero
section by the scalar $-v^{-X(s)}$. The other generators act by
left and right regular group multiplication. Their coefficient
operators commute across the two sides, proving P15.

At a marked level of positive value at $P_F$ the number of levels at
any $Y_C$ is finite, so strict chains have bounded
length by Proposition~\ref{prop:multgraph}. Now
Theorem~\ref{th:commpair}(2) is exactly the stated
equivalence at that point and level. The proof of
Theorem~\ref{th:oneorder} works on this level alone,
and the product spanning condition is fixed by the
leading table. Thus P15 extends to the whole facet.
The sign isomorphisms and Proposition~\ref{prop:multgraph}
finish the proof.
\end{proof}

\begin{example}\label{ex:marked}
In the product of two groups of type $A_1$ the
positive ray $a=b$ is a face of the arrangement
for ordered values. On the level $\{s,t\}$ the
two comparisons are opposite in the two chambers.
Both that level and the two singleton levels are
unmarked. For $I_2(4)$ at $a=b$ only the level
of the six elements in Example~\ref{ex:commpair}
is marked. In fact the same pair $s,sts$ works
throughout both incident chambers. On the face
$a=0<b$ even in the product example there is
just one incident positive chamber. Its comparison
of $1$ and $s$ marks the level of value zero.
The zero level is therefore marked, yet the calculation in the
proof excludes it from the semiprimeness tests.
\end{example}
\begin{proof}[Proof of Theorem~\ref{th:main}]
At integral weights P1 and P4 give {\rm(T)} by \cite[Lemma~4.1]{ZDegree}.
Apply Corollary~\ref{cor:fourinputs} and Theorem~\ref{th:local}
on each zero set. Theorem~\ref{th:spbound} proves {\rm(1)}.
Corollary~\ref{cor:sparr} and Theorem~\ref{th:fan}, followed by
sign changes, give the arrangement and linearity. By
Theorem~\ref{th:rigidity} this includes the leading trace and yields
{\rm(2)}. The same theorem and Corollary~\ref{cor:minarr} give {\rm(3)}.
For {\rm(4)} take weights $X,Y$ on the smaller and larger incident
facets. The lift $(X,Y)$ has the signs of the larger facet and
specializes weakly to $X$. Its partitions agree with those at $Y$
by {\rm(2)}. Apply Theorem~\ref{th:refine} and include the translations
of Section~\ref{sub:zero}.
\end{proof}

\end{document}